\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Affine cellular filtrations and sharp parameter walls},
  pdfauthor={Yifeng Zhang},
  pdfsubject={Three parameters, support ideals and the first affine cell ideal},
  pdfkeywords={Affine Hecke algebras, affine cellularity, unequal parameters, Kazhdan-Lusztig cells, support ideals, Bernstein centre}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\cc}{\mathfrak c}
\newcommand{\dd}{\mathfrak d}
\newcommand{\ba}{\mathbf a}
\newcommand{\la}{\lambda}
\newcommand{\spc}{\operatorname{sp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ol}{\overline}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[Affine cellular filtrations and parameter walls]{Affine cellular filtrations and sharp parameter walls}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}

\begin{abstract}
An affine cellular filtration describes the successive ideals of
a Hecke algebra by matrices over commutative algebras.
For unequal parameters the Kazhdan--Lusztig cells can change
even when the filtration specializes as a chain of free modules.
We construct an integral three-parameter chain in type $\widetilde C_n$
and prove that, for positive weights $(c,a,\ldots,a,b)$, its $r$th
support ideal is spanned by Kazhdan--Lusztig elements exactly when
$c>b+(2n-r-1)a$ for $1\le r\le n$, with a right cell crossing the two support
levels at equality.
We also construct filtrations from incident chambers in
$\widetilde C_2$ and $\widetilde G_2$ and characterize the
existence of a first affine cell ideal over $\C$ for semisimple
root data in terms of the translation lattice and the
involution on the centre.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider an affine signed permutation of $n$ coordinates. Its
translation part has between zero and $n$ nonzero entries.
In type $\widetilde C_n$ the span defined by a lower bound on
this number is a natural candidate for a two-sided ideal in
the Kazhdan--Lusztig basis. Which parameters make it an ideal?
In rank three, if the middle and right weights are one, the
answers for one, two and three nonzero entries have different
thresholds. The left weight must exceed five, four and three,
respectively. At each equality two elements on opposite sides
of the support boundary lie in a single right cell.

Kazhdan and Lusztig \cite{KL} introduced the cells in the
equal-parameter setting. Lusztig's theory of unequal parameters
\cite{LusztigCells,LusztigBook} relates their order to leading
coefficients. Bonnaf\'e \cite{BonSemi} proposed a finite
hyperplane arrangement controlling the partitions and asked
for integral filtrations relating incident facets. Guilhot
\cite{Guilhot} classified the partitions in the two affine
rank-two families with unequal parameters. The leading matrices
of Guilhot and Parkinson \cite{GPG,GPC} describe their cell
rings. In higher rank, Bonnaf\'e and Guilhot \cite{BGasym}
study the lowest two-sided cell when some weights are large.
Our support inequalities apply separately to each level. They
also force specified hyperplanes in every finite arrangement
controlling even one of the three cell partitions.

The cellular bases of Graham and Lehrer \cite{GL} encode
multiplication in each section by a bilinear form. Koenig and
Xi \cite{KX} allow the coefficients of that form to lie in
a finitely generated commutative algebra. In extended type $A$,
Berry \cite{Berry} works over $\Z[q^{\pm1}]$ without adjoining
a square root of $q$. We use the generic-parameter construction
of Guilhot and Miemietz
\cite[Theorem~1.1, Examples~3.6--3.7 and \S4.1]{GM}
for $\widetilde C_2$ and $\widetilde G_2$ over $\C[v^{\pm1}]$
as a point of comparison. For these families we pass to integral
cell sections from a prescribed chamber, including at zero
weights. The leading-ring method has precedents in
\cite{Cui,CuiY}. For the relation with the asymptotic algebra
of an affine cellular filtration see \cite{CKLS,CKL}.

For the three-parameter construction we start with the
polynomial part of the type $GL$ affine Hecke algebra
\cite{Blasiak}. At parameter one this is the crossed product
of a polynomial ring by a symmetric group. The graded theory
over $\C$ is developed by Kato
\cite[\S1.3, Theorem~2.3 and Remark~2.4]{Kato}.
Our decorated tableaux give an integral basis with a variable
Hecke parameter. We lift its factors using the Bernstein
presentation in type $\widetilde C_n$ \cite{DR} and the
weight-space method of \cite{Ram}. The number of occurrences
of an end generator controls the lift. At zero middle weight,
permutations of infinite dihedral factors instead lead to the
wreath product construction of \cite{Geetha,WrGreen}, extended
here to polynomial sections.

Two uses of finite Hecke algebras enter at different stages.
The independent-parameter chain uses the bitableau data of
Dipper, James and Mathas \cite{DJM,DJMathas}. Its construction
and the sharp inequalities are independent of a classification
of cells in arbitrary rank. To compare the residual cells we
use the finite wall filtrations in \cite{ZFinite}, based in
type $B$ on \cite{TangP,ZS}. The additional finiteness input
for the integral comparison with positive integer weights is
specified in Section~\ref{sub:alc}.

Finally, the translation lattice affects even the existence of
the first ideal. Guilhot \cite{GuilhotLow} treats the lowest
ideal in the extended setting. The lattice also enters the
description of based rings \cite{XieBased}. We apply the
Bernstein presentation \cite{LusztigGraded,Sol} and Steinberg's
criterion \cite{Steinberg} to an arbitrary first ideal.
This permits a direct comparison of root and weight lattices
in type $A_2$, including the action of the involution.

Write $H_n$ for the Hecke algebra of
$\widetilde C_n=\Z^n\rtimes W(B_n)$, $n\ge2$, over
$\mathcal A=\Z[v_0^{\pm1},u^{\pm1},v_n^{\pm1}]$.
The three parameters specialize to $v^c,v^a,v^b$ in diagram
order, with $a$ repeated on the interior nodes. The support
size $r(w)$ is the number of nonzero coordinates of the
translation of $w$. We use the dagger basis $c_w=C_w^\dagger$,
where $C_w$ is the bar-invariant Kazhdan--Lusztig element with
leading term $T_w$ and $T_s^\dagger=-T_s^{-1}$. A coordinate
ideal is spanned by a subset of this basis. A two-sided lower
set contains all predecessors under left and right multiplication.
An affine cellular chain
is a finite split filtration by ideals whose successive
bimodules are tensor squares of free columns over affine
commutative coefficient algebras, with the right action
specified in Section~\ref{sub:aff}. We use the linear
anti-involution $T_w^*=T_{w^{-1}}$. A first ideal means a
nonzero affine cell ideal in the algebra itself.
For integral assertions the ordered group of exponents is
finitely generated. Set $M_r=b+(2n-r-1)a$ for $1\le r\le n$
and $M_0=M_1$.

\begin{theorem}[Main results]\label{th:main}
\begin{enumerate}
\item The algebra $H_n$ has an affine cellular chain over
$\mathcal A$ which specializes under every change of scalars.
Its labels are triples $(k,\lambda,\nu)$ with $0\le k\le n$,
$\lambda$ a partition of $k$, and $\nu$ a cellular label of
the finite algebra of type $B_{n-k}$. The groups of labels
$k\ge r$ span ideals $I_r$.
\item For $a,b,c>0$ and $1\le r\le n$ we have
\[
  I_r\text{ is a coordinate ideal}
  \ \Longleftrightarrow\
  \{w:r(w)\ge r\}\text{ is a two-sided lower set}
  \ \Longleftrightarrow\ c>M_r .
\]
At equality a single right cell meets support sizes $r-1,r$.
For $a,b\ge0$ the strict inequality still suffices, and in
this region the Kazhdan--Lusztig basis of $I_r$ has the indicated
indices. Any finite arrangement controlling the left, right
or two-sided partition in signed weight space contains the
$4n$ hyperplanes forced by these crossings. With the finite
type $B$ input in Section~\ref{sub:finiteinput} the lower
bound is $8n+1$.
\item For $\widetilde C_2$ and $\widetilde G_2$,
Bonnaf\'e's Conjecture~B holds and each incident chamber
gives an integral affine cellular chain refining the two-sided
cells on the face. Such chains also exist in infinite dihedral
type and on $a=0$ in $\widetilde C_n$, with incidence taken
inside that hyperplane in the latter case. Under the finiteness
input of Section~\ref{sub:alc}, on the ray $c>0$, $a=b=0$
the augmented integral cell modules of support size $r$ admit
filtrations from any positive integer weight $Y$ with
$c_Y>M_r(Y)$.
\item For a complex affine Hecke algebra with semisimple root
datum and nonzero parameters, a first ideal in the ordinary
flip convention exists exactly when the translation algebra
is free over the centre and $*$ fixes the centre pointwise.
Among irreducible nonextended affine Weyl groups the list is
\[
 \widetilde A_1,\quad \widetilde C_n\ (n\ge2),\quad
 \widetilde G_2,\quad \widetilde F_4,\quad \widetilde E_8 .
\]
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} specifies the parameters, cell conventions
and external results. Section~\ref{sec:wr} constructs the
polynomial basis. Section~\ref{sec:allC} lifts it to three
parameters. Section~\ref{sec:sharp} proves the sharp inequalities,
identifies the crossings and derives the forced hyperplanes.
Section~\ref{sec:aff} proves the transfer statement and treats
the two rank-two families and infinite dihedral type.
Section~\ref{sec:middle} constructs the chain on the middle
hyperplane and compares its cells with the residual finite
groups. Section~\ref{sec:obstruction} classifies first ideals,
compares the right actions and gives a growth obstruction
outside finite and affine type.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Hecke algebras, cells and changes of weight}\label{sub:KL}
Let $(W,S)$ be a Coxeter system of finite rank. Write $\ell$
for length and $\le$ for Bruhat order. A weight $X$ assigns to
each conjugacy class of simple reflections a value in a totally
ordered abelian group $\Gamma$. Extend it additively along
reduced words. With $A=\Z[\Gamma]$ and monomials $v^\gamma$,
$\gamma\in\Gamma$, the algebra $\HH_X$ has standard basis
$T_w$, braid relations and
\[
       (T_s-v^{X(s)})(T_s+v^{-X(s)})=0 .
\]
The semilinear bar inverts the monomials and takes $T_w$ to
$T_{w^{-1}}^{-1}$. The bar-invariant $C_w$ belongs to
$T_w+\sum_{y<w}\Z[\Gamma_{<0}]T_y$. We use both $C_w$ and its
image $c_w=C_w^\dagger$ under the linear automorphism
$T_s^\dagger=-T_s^{-1}$. The linear anti-involution
$T_w^*=T_{w^{-1}}$ commutes with $\dagger$. The two bases
have the same structure constants
\[
       c_xc_y=\sum_z h_{x,y,z}c_z,\qquad \ol h_{x,y,z}=h_{x,y,z}.
\]
See \cite{KL,LusztigCells,LusztigBook,Giso}. Unless stated
otherwise, coordinate spans refer to $c_w$ and products are
taken before any scalar reduction. Augmentation sets every
monomial equal to one and recovers $\Z[W]$.

Write $z\le_L y$ if $z$ can be reached from $y$ by following
nonzero coefficients in successive left products by $c_s$,
$s\in S$, allowing the empty path. Use right products for
$\le_R$ and either side for $\le_{LR}$. Mutual reachability
defines the corresponding cells. A lower set contains every
predecessor of each of its elements. Its span is an ideal on
the indicated side. The module $V_D$ for a cell $D$ is the
quotient of its weak lower span by its strict lower span
\cite[\S8]{LusztigBook}. A two-sided quotient carries an
internal product as well as the two external actions. All
these spans are direct sums, also for infinite $W$. Inversion
exchanges the one-sided preorders.

A weak specialization $Y\to X$ is a group homomorphism
$\psi\colon\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Denote the induced scalar extension by $\spc$,
identifying standard bases. In the lexicographic weight
$Y^\flat=(X,Y)$ the first coordinate is dominant, and
projection gives $Y^\flat\to X$. We need the constant transition
\begin{equation}\label{eq:atrans}
 b_w=\spc(c_w^Y)=c_w^X+\sum_{y<w}n_{yw}c_y^X,\qquad n_{yw}\in\Z .
\end{equation}
This is \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}.
For clarity, triangular inversion in the $C$-bases leaves
all exponents nonpositive. Bar invariance forces each coefficient
to be constant. Apply $\dagger$. Each lower Bruhat interval is
finite, so the proof is unchanged in the present setting.
Independent changes of signs of the simple weight classes act
by $T_s'\mapsto\epsilon_s T_s$ and $c_w'\mapsto\epsilon_w c_w$
with the corresponding sign character $\epsilon$. This
preserves the partitions and commutes with $*$
\cite[\S2]{BonSemi}.

An arrangement consists of finitely many hyperplanes given
by integral linear forms on the weight classes. A facet
specifies the signs of all the forms, a chamber has no zero
signs and incidence allows signs to become zero. In
Bonnaf\'e's Conjecture~A the three partitions are constant
on each facet. On a face the equivalence is generated by the
incident chamber equivalences and translations by the
zero-weight parabolic on the appropriate sides.
Conjecture~B asks, for any one incident chamber, for a
filtration of the augmented integral module of a face cell
by the augmented modules of the chamber cells in it. One may
group them in direct sums and must respect the preorder,
smaller cells first \cite[\S\S3--4]{BonSemi}.
We call a chain a refinement of the two-sided cells if it
orders their lower ideals and then inserts steps inside each
successive quotient.

\subsection{Cellular bases, affine cell ideals and the flip}\label{sub:aff}
For an ordinary cellular algebra over a commutative ring $k$,
the basis consists of $b^\nu_{ij}$ on pairs of indices of each
label $\nu$ in a finite poset. We use smaller labels first,
$(b^\nu_{ij})^*=b^\nu_{ji}$, and require that
$h b^\nu_{ij}$ modulo smaller labels be a linear combination
of $b^\nu_{pj}$ with coefficients independent of $j$.
The corresponding free column is the cell module. In the
section at a label, a symmetric form $\beta$ gives the product
\begin{equation}\label{eq:GL}
      (x\otimes y)(z\otimes t)=\beta(y,z)x\otimes t .
\end{equation}
Over a split semisimple field the sections are the simple
matrix blocks, with nondegenerate forms
\cite[\S\S1--3]{GL}.

We use the nonextended affine Coxeter groups unless an extension is
specified. We will use the following form of Koenig and Xi's
definition \cite[Definition~2.1 and Proposition~2.2]{KX}.
Let $H$ be a unital algebra with involution $*$ over a noetherian
domain $k$. An \emph{affine cell ideal} $I$ is a $*$-stable ideal
with a bimodule presentation
\begin{equation}\label{eq:affdef}
     I\simeq\Delta\otimes_B\Delta',\qquad
     \Delta=V\otimes_k B,\qquad \Delta'=B\otimes_k V.
\end{equation}
Here $B$ is a finitely generated commutative $k$-algebra with
involution $\nu$, $V$ is finite free over $k$, and $\Delta$ is an
$H$--$B$-bimodule with the usual right action. The right action
on $\Delta'$ is obtained from the left action on $\Delta$ by $*$
and interchange of factors. The involution on the ideal is
$v\otimes b\otimes w\mapsto w\otimes\nu(b)\otimes v$.
An \emph{affine cellular} algebra has a finite filtration by
$*$-stable ideals, split as $k$-modules by $*$-stable complements,
whose sections are affine cell ideals of the corresponding quotients.
In the integral chains below $\nu=1$. In coordinates the actions are
$X\mapsto\rho(h)X$ and $X\mapsto X\rho(h^*)^{\rm tr}$ on
$\Mat_m(B)$, where $m=\rank_k V$. We verify the bimodule condition
directly. For integral affine assertions we take the parameter
group finitely generated, so that $k=\Z[\Gamma]$ is a Laurent
polynomial ring. Extra parameters can always be added by base change.
Over an arbitrary commutative target ring, specialization of a chain
means specialization of its split inclusions, tensor presentations
and action formulas. When the target is a noetherian domain this
again gives affine cellularity in the stated sense.

The right-action convention in~\eqref{eq:affdef} is the
ordinary interchange in \cite[Definition~2.1]{KX} and
\cite[Definition~1]{CKL}. In particular $\nu$ occurs in the
involution on the ideal. In Section~\ref{sec:obstruction} we
also examine a different requirement on the right action,
$Xh=X\nu(\rho(h^*))^{\rm tr}$, and the condition on multiplication
alone, $X\circ Y=X\Psi Y$, with $\Psi\in\Mat_m(B)$.
The latter is the generalized matrix algebra used in
\cite[Proposition~2.2]{GM} and \cite[Definition~4.2]{GuilhotLow}.
If it contains a central non-zero-divisor, the endomorphisms of
its right regular module are ordinary left matrix multiplications,
and conversely on the other side
\cite[Proposition~2.2]{CKLS}.

We will lift the flip before specializing the ring. Suppose
the earlier steps have a basis permuted by $*$ and the base
has no $2$-torsion. For a fixed quotient vector and a lift $x$,
$x^*-x$ is skew in the earlier steps. The fixed basis vectors
have coefficient zero. Grouping the two-element orbits gives
$x^*-x=y-y^*$, so $x+y$ is fixed. A nonfixed pair lifts by
taking any lift and its adjoint. This argument from the proof
of \cite[Lemma~10.1]{ZFinite} works for an infinite basis
because each vector has finite support.

\subsection{Partitions and a Hall--Littlewood identity}\label{sub:HL}
A partition $\la\vdash n$ of
$n$ is a weakly decreasing list of positive row lengths of sum $n$.
Its diagram is left justified, with rows numbered from the top.
Write $\la'_j$ for column heights and $m_j=m_j(\la)$ for the
number of parts of size $j$. Dominance $\mu\unlhd\la$ means
$\sum_{i\le h}\mu_i\le\sum_{i\le h}\la_i$ for each $h$,
appending zeros. A removable box is the last box in the last
row of some length $j$. Write $\la\downarrow j$ for the resulting partition. A bipartition
of $n$ is an ordered pair of partitions of total size $n$.
The empty partition has size zero.
A standard tableau fills the boxes with $1,\ldots,n$ once
each, increasing along rows and columns. Row positions are
numbered from left to right. The length $\ell(\la)$ is the
number of rows.

For the higher rank construction we record a consequence of the
one-box Pieri rule and the scalar product for Hall--Littlewood
functions \cite[Chapter~III, \S\S3--5]{Mac}.
Put
\begin{align*}
 [r]_q&=1+q+\cdots+q^{r-1},&
 b_\la(q)&=\prod_{j\ge1}\prod_{u=1}^{m_j}(1-q^u),\\
 d_\varnothing(q)&=1,&
 d_\la(q)&=\sum_{j:m_j>0}[m_j]_q\, d_{\la\downarrow j}(q).
\end{align*}
Then
\begin{equation}\label{eq:hilbert}
            \sum_{\la\vdash n}\frac{d_\la(q)^2}{b_\la(q)}
                        =\frac{n!}{(1-q)^n}.
\end{equation}
Indeed the Pieri coefficient from $\la\downarrow j$ to $\la$
for multiplication by the first power sum is $[m_j]_q$ in
the Hall--Littlewood $P$-basis. Thus the coefficients of the
$n$th power of that sum are $d_\la(q)$. Its squared norm is
$n!/(1-q)^n$ and the orthogonal basis elements have squared
norms $1/b_\la(q)$. We use only the numerical identity
\eqref{eq:hilbert}. Compare the graded branching in
\cite{GarPro,Kato}. For a graded free module with finite ranks
in each degree its Hilbert series is the generating series of
those ranks.

\subsection{The Bernstein subalgebra and a freeness theorem}\label{sub:bern}
We work first over $\C$ and specify the integral generators below.
Let $W_0$ be a finite Weyl group and $Q\subseteq X_0
\subseteq P$ lattices between the root and weight lattices of a
semisimple root system. Our root system is chosen so that $X_0$
is the \emph{translation} lattice. Thus the affine Coxeter group
has $X_0=Q$ for the dual of the root system used to name the affine
diagram. For the complex affine Hecke algebra $H$ of this root
datum with nonzero parameters put
\[
 T=\C[X_0],\quad Z=T^{W_0},\quad L=\Frac(T),\quad
 K=\Frac(Z),\quad N=|W_0|.
\]
The Bernstein presentation embeds $T$ in $H$, with basis
$\theta_x$ of $T$ satisfying $\theta_x\theta_y=\theta_{x+y}$.
For dominant $x$ in $Q$, $\theta_x$ is the normalized translation
$T_{t_x}$. Multiplication identifies $H$ as a vector space with
$T\otimes_{\C} H(W_0)$, where $H(W_0)$ is the finite Hecke
subalgebra. One has
\begin{equation}\label{eq:bern}
 Z(H)=Z,\qquad K\otimes_Z H\simeq L\rtimes W_0
                      \simeq\End_K(L)=\Mat_N(K).
\end{equation}
These are the Bernstein presentation and rational intertwiner
theorem \cite[\S\S3,5]{LusztigGraded},
\cite[Theorems~1.8, 1.10, (1.19) and Proposition~1.12]{Sol}.
The last isomorphism is the action on the Galois field $L/K$.
In the affine Coxeter case all nonzero simple parameters constant
on conjugacy classes are allowed. We use the linear involution
$T_w^*=T_{w^{-1}}$. For a dominant $\lambda\in Q$ and the longest finite element
$w_0$, the products in $w_0t_{-w_0\lambda}=t_{-\lambda}w_0$
are length-additive by the affine length formula
\cite[\S1.4, (1.17)--(1.18)]{Sol}. Indeed $-w_0\lambda$ is
dominant. Each positive-root direction then contributes its
translation distance plus one separating wall for $w_0$.
In our normalization this gives
\begin{equation}\label{eq:thetaadj}
   \theta_\lambda^*
       =T_{w_0}\theta_{-w_0\lambda}T_{w_0}^{-1}\qquad(\lambda\in Q).
\end{equation}
The formula extends from dominant weights in $Q$ to all of $Q$
by taking differences and using commutativity.

We need the following complex form of Steinberg's theorem on
Pittie's freeness property \cite[Theorem~1.2 and Main Lemma~3.1]{Steinberg}.
Let $\omega_i$ be the fundamental weights, $d_i$ the orders of
their images in $P/X_0$. Then
\begin{equation}\label{eq:pittie}
 T\text{ is free over }Z
 \quad\Longleftrightarrow\quad
 X_0=\bigoplus_i\Z d_i\omega_i
 \quad\Longleftrightarrow\quad
 \prod_i d_i=[P:X_0].
\end{equation}
For the forward implication Steinberg's proof of (b) to (c) in
his Main Lemma starts with the complex group rings. The reverse
implication already holds integrally. The second equivalence
uses the evident lattice inclusion and equality of indices.
In particular, for a simple root system and $X_0=Q$, the condition
is $P=Q$ or the adjoint group is an odd special orthogonal group,
including the low-rank identifications. For the monoid descriptions
of these invariant rings see \cite[Theorem~2.1 and \S\S3--8]{Hamm}.

We also use Steinberg's homogeneous basis for $\C[P]$ over
$\C[P]^{W_0}$ \cite[Theorem~2.2]{Steinberg}. The homogeneity
here refers to $P/Q$. In the orbit construction the Weyl
group preserves each degree since a simple reflection changes
a weight by a root multiple.

\subsection{Bernstein generators for the constructions in types
\texorpdfstring{$A$ and $C$}{A and C}}\label{sub:bernC}

We give the precise conventions for the integral form of this
presentation. Use an indeterminate $u$ for the middle generators
$T_i$ and put $\delta=u-u^{-1}$, so $T_i^2=1+\delta T_i$.
In the polynomial part of the type $GL_k$ affine Hecke algebra
use commuting variables $X_1,\ldots,X_k$ with
\begin{equation}\label{eq:bernA}
 T_i X_{i+1} T_i=X_i,\qquad
 T_i X_j=X_j T_i\quad(j\notin\{i,i+1\}).
\end{equation}
The positive algebra $\mathcal P_k$ has basis $X^\alpha T_w$,
$\alpha\in\Z_{\ge0}^k$, $w\in S_k$, over $\Z[u^{\pm1}]$.
This is the positive part studied in \cite[\S4]{Blasiak}, with
the ordering of the variables fixed by~\eqref{eq:bernA}.
The involution $\#$ fixing $X_i,T_i$ is the one used here.
Symmetric polynomials in a consecutive block commute with its
finite Hecke algebra. The formula for moving a polynomial past
a generator is
\begin{equation}\label{eq:divdiff}
 T_i f=(s_i f)T_i+\delta X_i\frac{f-s_i f}{X_i-X_{i+1}},
\end{equation}
where $s_i$ swaps the variables. It follows on the generators
from~\eqref{eq:bernA} and extends by multiplication.
Laurent variables give the full type $GL$ algebra.

For type $\widetilde C_n$ take the coefficient ring
\[
 \mathcal A=\Z[v_0^{\pm1},u^{\pm1},v_n^{\pm1}]
\]
and the diagram $0,1,\ldots,n$ with exterior bonds of order
four, interior bonds of order three. The generator $T_0$ has
parameter $v_0$ and $T_n$ has parameter $v_n$. In the usual
affine realization the corresponding reflections replace the
first coordinate $x$ by $1-x$ and the last by its negative.
The other reflections interchange neighbors. Thus the group
is $\Z^n\rtimes W_0$ with $W_0$ the signed permutation group
on $n$ letters. Write $H_n$ for this affine Hecke algebra,
$G_n$ for its finite subalgebra on nodes $1,\ldots,n$.
For a single coordinate use the infinite dihedral group with
its two indicated end parameters. Put
\[
 R_i=T_i\cdots T_{n-1}T_nT_{n-1}\cdots T_i,\qquad
 X_1=T_0 R_1,\qquad X_{i+1}=T_i^{-1} X_i T_i^{-1}.
\]
These $X_i$ are $\theta_{\epsilon_i}$ for the coordinate vectors
$\epsilon_i$. In particular $H_n$ has basis $X^\alpha T_w$,
$\alpha\in\Z^n$, $w\in W_0$, and also the reverse basis
$T_w X^\alpha$. In addition to~\eqref{eq:divdiff} we have
\begin{equation}\label{eq:bernC}
 T_n f=(s_n f)T_n+
  \big((v_n-v_n^{-1})+(v_0-v_0^{-1})X_n^{-1}\big)
                 \frac{f-s_n f}{1-X_n^{-2}},
\end{equation}
where $s_n$ inverts $X_n$. These are the Bernstein relations of
\cite[\S\S3--5]{LusztigGraded} and
\cite[Theorems~2.2--2.3, (2.24)--(2.27)]{DR}, numbering from
the opposite end in the latter. The formula for $X_1$ uses the
reduced word for translation by $\epsilon_1$. In particular
\[
 X_i R_i^{-1}=T_{i-1}^{-1}\cdots T_1^{-1} T_0 T_1\cdots T_{i-1}.
\]
For $i=n$ the quadratic for this conjugate of $T_0$ gives
$T_n X_n=X_n^{-1}T_n+(v_n-v_n^{-1})X_n+(v_0-v_0^{-1})$,
which checks the parameter order in~\eqref{eq:bernC}.
The presentations are integral. Indeed the relations give the
specified spanning sets over the Laurent coefficient ring,
since the divided differences are Laurent polynomials and
$T_0=X_1R_1^{-1}$. Independence follows over the fraction field
from the Bernstein basis. Equivalently all identities can be
tested at algebraically independent positive real parameters.
As in Section~\ref{sub:bern}, $w_0=-1$ gives
\begin{equation}\label{eq:Xstar}
                       X_i^*=T_{w_0} X_i T_{w_0}^{-1}.
\end{equation}

For the finite factor $G_m$ we can use the integral cellular
basis of Dipper, James and Mathas
\cite[Theorem~3.26]{DJMathas}, \cite[Theorem~3.1]{MathasUnits}.
Numbering from the sign-change end, take the cyclotomic
generator $v_nT_n$ and adjacent generators $uT_{n-i}$,
$1\le i<m$, so the parameters are $v_n^2,-1$ and $q=u^2$.
The cellular involution fixes all these generators. Only
existence of this datum, with no assertion about its supports,
is needed for the independent-parameter construction.
The generic fibre is split semisimple by the separation criterion
of \cite[\S2]{MathasUnits}.

For induction one may retain all the Laurent variables and omit
some finite generators. A block of $k$ initial coordinates
split into consecutive intervals and a remaining block of $n-k$
coordinates then give the tensor product of the type $GL$
algebras on the intervals and the type $\widetilde C$ algebra
on the remaining block. Its new left generator is
$X_{k+1} R_{k+1}^{-1}$ when $k<n$. This follows directly from
the relations and the two Bernstein bases. The algebra is free
as a right module over this subalgebra, using the shortest representatives
$d$ of the cosets $d W_J$ in $W_0$, where $W_J$ is the finite
subgroup of the blocks.

We use a standard consequence of Tits' deformation theorem
\cite[\S7.4]{GP}. For the finite parabolic Hecke algebras,
generic restriction multiplicities in a free family agree with
those at parameters one. Indeed over the completion at the
characteristic-zero group algebra point, primitive idempotents
lift and their ranks on free modules are constant. We only
apply this observation when both the finite algebra and the
module are defined at that point. The group algebras here are
split in characteristic zero.

Two familiar tools occur in the lifting arguments.
On a weight space on which the eigenvalues of two adjacent
variables are distinct, the correction of a finite generator
by the divided-difference term of~\eqref{eq:divdiff}
interchanges the two eigenvalues. Compare the seminormal
construction in \cite[Theorem~3.1]{Ram}. The finite parabolic
Jucys--Murphy elements obtained by successive operations
$Y\mapsto T_iYT_i$ commute within each family
\cite[Example~2.16]{MathasSeminormal}. We derive the precise
formulas used here to keep track of invertibility over fields
of arbitrary characteristic.

\subsection{Length and parabolic factors in affine type
\texorpdfstring{$C$}{C}}\label{sub:alc}
We recall the length tests used below. For the parabolic
decompositions and the criterion by positive roots see
\cite[\S\S2.4, 4.4]{BjBr} and for the alcove realization see
\cite[\S2]{BGasym}. Write $t_\eta$ for translation by $\eta$.
The fundamental alcove in our coordinates is
\[
          \mathscr A_0=\{x:1/2>x_1>\cdots>x_n>0\}.
\]
A left descent means that the corresponding wall separates
$w\mathscr A_0$ from $\mathscr A_0$. For right descents use
$w^{-1}\mathscr A_0$. For a finite standard parabolic $U$, write
$w=h w'$ with $h\in U$ and $w'$ shortest in $Uw$. Lengths add.
The positive roots of $U$ taking negative values on
$w\mathscr A_0$ are the left inversions of $h$. Their weights
sum to the weight of $h$, by the inversion sequence of a reduced
expression. If $P\subset U$ is a standard parabolic and
$h=jf$ with $j\in P$ and $f$ shortest in $Ph$, then the
sum over roots outside $P$ is the weight of $f$. Indeed $j$
permutes the positive roots outside $P$ and preserves weights.

For the finite group $W_0$ the positive roots, up to scale, are
$x_i$ and $x_i\pm x_j$ for $i<j$, with weights $b$ on the
single-coordinate roots and $a$ on the others. Here and below
the weights along the diagram are $c,a,\ldots,a,b$. For the
parabolic on $0,\ldots,r-1$ the positive roots outside its
permutation subgroup are $1/2-x_i$ and $1-x_i-x_j$ on the
first $r$ indices. These descriptions follow by signed
permutations about $0$ and $1/2$, respectively.
For a dominant $\lambda$ with
$\lambda_1\ge\cdots\ge\lambda_n\ge0$, $T_{t_\lambda}=X^\lambda$
by the Bernstein convention. Finally the number of occurrences
of $s_0$ in any reduced word for $t_\eta v$, $v\in W_0$, is
$\sum_i|\eta_i|$. Indeed these are precisely the separating
walls $x_i\in\frac12+\Z$, counted along a minimal gallery. The
coordinate of $t_\eta v\mathscr A_0$ lies strictly between
$\eta_i-1/2$ and $\eta_i+1/2$.

For the comparison with positive integer weights in arbitrary
rank in Theorem~\ref{th:relativeB} we need a finite number of
cells. For positive integer weights on $\widetilde C_n$,
boundedness holds by
\cite[Theorem~1.3]{CHbound}, and P1--P15 hold by
\cite[Theorem~1]{TangP}. The Coxeter form is positive semidefinite
in affine type, so the group is tame in the sense of
\cite[\S1.11]{LusztigBook}. Thus the hypotheses of
\cite[\S18.1 and Theorem~18.2]{LusztigBook} give finitely many
left, right and two-sided cells. For the broader extended affine
statement see \cite[Theorem~1.1]{TangAff}.

\subsection{Finite parabolic input}\label{sub:finiteinput}
The finite algebra on $m$ signed coordinates will occur with
weights $a$ on adjacent transpositions and $b$ at the sign
change. Write $\mathfrak B_m$ for this group.
A residual group on zero coordinates is trivial. The positive type $B_m$ cell-ring input is
\cite[Theorem~4.1]{TangP}. For $m\ge2$ the finite partition
arrangement is
\[
        a=0,\qquad b=0,\qquad b=\pm ja\quad(1\le j<m).
\]
We use incidence and the integral augmented comparison for
any incident chamber in \cite[Theorem~4.9 and \S5]{ZS},
\cite[Table~1 and Corollary~4.4]{ZFinite}. The positive
chamber $b>(m-1)a$ is incident to $a=0,b>0$. At the origin
each partition has one cell. These assertions in ranks zero
and one follow directly. By \cite[Corollary~13.6]{ZFinite},
at an interior positive wall $b=ja$ the number of cells of
each of the three kinds is strictly smaller than on either
adjacent open chamber.

When we prescribe the finite cell support of an algebra
basis, we use \cite[Theorem~12.6]{ZFinite}. At any weight it
provides an integral cellular basis for the standard involution
in constant combinations of $c_w$, supported on the finite
two-sided cells, with an optional refinement from any chosen
incident chamber. This result is used for the last assertion
of Corollary~\ref{cor:resKL}. The count on a positive wall is
used for Theorem~\ref{th:morewalls}. Neither assertion is
needed to construct the independent-parameter chain or to
prove the equivalence in Theorem~\ref{th:shell}.

\subsection{The cell-ring hypotheses for transfer}\label{sub:asym}
We state exactly what we require in Section~\ref{sec:aff}.
Suppose $\ba(z)=\max_{x,y}\deg h_{x,y,z}$ exists for every
$z$, with degree the largest exponent present. Define the
free group $J$ on $t_w$, with product
\[
    t_xt_y=\sum_z [v^{\ba(z)}]h_{x,y,z}\ t_z.
\]
Write $J_\cc$ for the span of a two-sided cell $\cc$.
The following list consists of consequences of Lusztig's
P1--P15 \cite[\S\S14,18]{LusztigBook}, \cite[\S2]{Giso}.
We use it only for the groups and weights justified below.
\begin{definition}[Cell-ring hypotheses]\label{prop:P}
We require finitely many left cells and the following identities.
\begin{enumerate}
\item The function $\ba$ is constant on each two-sided cell
and strictly increases on passing to a strictly smaller one.
Two-sided cells are inversion-stable. Distinct left cells in
one two-sided cell are left incomparable, and similarly on the
right.
\item The product is associative with $t_w^*=t_{w^{-1}}$, and
$J$ is the direct sum of the unital rings $J_\cc$.
A nonzero term $t_z$ of $t_xt_y$ requires all three indices
in one two-sided cell and
$y\sim_L z$, $x\sim_R z$, $x\sim_L y^{-1}$.
\item For each left cell $D$ there is a distinguished element
$d$ and a sign $n_d$ such that $e_D=n_dt_d$ is a self-adjoint
idempotent. Right multiplication by $e_D$ selects the coordinates
of $D$, left multiplication those of $D^{-1}$. The sum for
$D\subseteq\cc$ is the unit $e_\cc$ of $J_\cc$. The trace
$\tau$ has $\tau(t_xt_y^*)=\delta_{xy}$.
\item On $V_\cc$ the left and right actions commute even when
the two sets of exponents are put in independent copies of the
coefficient group.
\end{enumerate}
\end{definition}

For positive weights, (1) and the support in (2) use
P4, P8--P11 and P14. The signed units and trace use P2,
P3, P5, P7 and P13, as in \cite[\S18]{LusztigBook}.
The last assertion is P15 restricted to the section, since
an intermediate index between two indices of $\cc$ lies
in $\cc$. Compare \cite[Proposition~2.3]{ZFinite}.

At zero weights let $I$ be the zero nodes and $G=W_I$.
After sign transport the reflection subgroup $\widetilde W$
with simple generators the $G$-conjugates of $S\setminus I$
has positive weights. By \cite{BonDyer} and
\cite[Proposition~2.10 and Corollaries~2.12--2.13]{BonSemi}
we have $W=\widetilde W\rtimes G$ and
$c_{xg}=\widetilde c_x u_g$, $u_g=(-1)^{\ell(g)}T_g$. Thus
\begin{equation}\label{eq:cross}
       c_{xg}c_{yh}
        =\sum_z\widetilde h_{x,\,g y g^{-1},\,z}\, c_{zgh}.
\end{equation}
The left cells are $G\widetilde D$ for left cells
$\widetilde D$ in the subgroup, the right cells are their
inverses and the two-sided cells are $G\widetilde\cc G$.
The formula also works for any chosen subset of the zero
classes, leaving the other zero weights on the subgroup.

If the hypotheses hold for the positive subgroup, they pass
to this product. Indeed $\ba(xg)=\widetilde{\ba}(x)$ and
$J=\widetilde J\rtimes G$, with $t_{xg}=\widetilde t_x[g]$.
Comparisons are comparisons of translates. The column unit is
$\widetilde e_{\widetilde D}$ and the trace vanishes on every
nonidentity group component. To check (4) on $\widetilde c_y u_h$
with multipliers $\widetilde c_x u_g$ and $\widetilde c_z u_k$,
use the positive identity on the cell of $gyg^{-1}$ with
multipliers $\widetilde c_x$ and $\widetilde c_{ghz(gh)^{-1}}$.
The resulting component in both orders is $ghk$. If every
weight vanishes, there is a single cell and the assertion
reduces to the two actions on a group ring.

\subsection{Rank-two partitions and leading matrices}\label{sub:ranktwo}
We fix the notation for the two affine rank-two families with
unequal weights. In type $\widetilde G_2$ the weights along
the edges labelled $6,3$ are $a,b,b$. In type $\widetilde C_2$
they are $c,a,b$ along the edges labelled $4,4$. In addition to
the coordinate hyperplanes use the following forms, up to sign,
where the signs in~\eqref{eq:affwalls} can be chosen independently.
\begin{equation}\label{eq:affwalls}
\begin{array}{c|l}
\widetilde G_2 & a\pm b,\quad 2a\pm3b,\quad a\pm2b\\
\widetilde C_2 & a\pm b,\quad a\pm c,\quad b\pm c,\quad
                  a\pm b\pm c,\quad 2a\pm b\pm c.
\end{array}
\end{equation}
Guilhot proves the partition and incidence statements of
Conjecture~A for integer weights
\cite[Theorems~5.2 and~5.4]{Guilhot},
\cite[Theorems~5.5 and~5.6]{BonSemi}.
We use the following results of Guilhot and Parkinson at positive
integer weights. The theorem numbers refer to the indicated preprints.
\begin{enumerate}
\item The partitions are finite and the two-sided orders are given
in \cite[Fig.~2]{GPG} and \cite[Figs.~3--4]{GPC}.
The numbers $\ba$ on the cells are integral linear forms on each
facet. The distinguished elements are fixed there. See
\cite[Table~1, Corollary~7.19 and Theorem~8.13]{GPG} and
\cite[Table~2, Corollary~6.2 and Theorem~7.8]{GPC}.
\item The conditions of Definition~\ref{prop:P} hold in these two types by
\cite[Corollary~2.7 and \S\S7--9]{GPG} and
\cite[Theorem~1.7, \S\S6--7, in particular Theorem~7.13]{GPC}.
\item In an open chamber the integral leading matrices are, up
to signs, all $bE_{ij}$ with $b$ running over the indicated basis
of $B_0$ in Table~\ref{tab:generic}. The leading matrices represent
the product on $J_\cc$. Only the open-chamber formulas are used
in this assertion.
\end{enumerate}

\begin{table}[ht]
\centering\small
\caption{The open-chamber matrices. The cell names $\Gamma_i$ are
those of Guilhot and Parkinson within each type.}\label{tab:generic}
\begin{tabular}{@{}llcl@{}}
\toprule
Type & Cell & Matrix size & $B_0$ and basis\\
\midrule
$\widetilde C_2$ & lowest & $8$ & $\Z[z_1,z_2]$, Weyl characters\\
 & infinite, other & $4$ & $\Z[z]$, $S_j(z)$\\
 & finite & $\sqrt{|\cc|}$ & $\Z$, $1$\\
\midrule
$\widetilde G_2$ & lowest & $12$ & $\Z[z_1,z_2]$, Weyl characters\\
 & infinite, other & $6$ & $\Z[z]$, $S_j(z)$\\
 & $\Gamma_3$ & $3$ & $\Z[u]/(u^2-1)$, $1,u$\\
 & finite, other & $\sqrt{|\cc|}$ & $\Z$, $1$\\
\bottomrule
\end{tabular}
\end{table}

For $\widetilde C_2$ the formulas are
\cite[Theorems~5.1, 6.4, 6.15, 6.21, 6.22]{GPC},
using $b>c$ after diagram symmetry. For $\widetilde G_2$ use
\cite[Theorem~5.1 and its proof, Proposition~5.3, Theorem~6.6
and Corollary~7.14]{GPG}. For $a>b$ the two blocks in the
six-dimensional matrices for $\Gamma_3$ give the regular
representation of $\Z[u]/(u^2-1)$ on each pair. We give the
calculation for $0<a<b$ in the proof of Lemma~\ref{lem:openaff}.
Here $S_j$ are the rank-one characters, with $S_{-1}=0$, $S_0=1$, $S_1=z$,
$S_{j+1}=zS_j-S_{j-1}$. For the lowest cell the dominant translation
monoid in the formulas is free on two fundamental weights, as in
\cite[\S\S2.1, 2.6]{GPC} and \cite[\S\S3--4]{GPG}. Its characters
give a polynomial ring by highest weight triangularity. All these
bases are self-dual for extraction of the coefficient of the trivial
character in the product. For the character bases this follows from
duality and $w_0=-1$ in the corresponding finite Weyl group, where
$w_0$ is its longest element.

For the infinite dihedral group we use the cell partitions, the
generator products and P1--P15 of \cite[\S\S7--8, 15, 17]{LusztigBook}.
For equal positive affine weights we use the split case of
\cite[\S15]{LusztigBook} and finiteness of the set of left cells
\cite[Theorem~18.2]{LusztigBook}.

\subsection{Further inputs for the comparisons}\label{sub:comparisons}
For positive weights in an irreducible affine Weyl group,
let $w_I$ be the longest element of a finite standard
parabolic $W_I$. Take the maximum of $X(w_I)$ over proper
subsets of $S$. The lowest two-sided cell is the set of
elements admitting a reduced factor $w_I$ attaining this
maximum \cite[Example~3.11 and Theorem~5.4]{BGasym}.
For such $I$, all elements with reduced suffix $w_I$ are
left equivalent to $w_I$. This is the empty-tail case of
the left-cell decomposition there. Indeed $sw_I$ has weight
below the maximum for $s\in I$, so the empty tail is
admissible. Inverting gives the reduced-prefix assertion.

For the numerical comparison with graded Hecke algebras
we use only the half-integral exceptional ratios of type $B$
in \cite[Corollary~6.5]{OS} and the normalization
$d=(b-c)/(2a)$ in \cite[(6), \S6.3]{TangP}.
For a permutation action on tensor factors, the wreath product
is the semidirect product algebra with the symmetric group.
The finite cellular construction of \cite{Geetha,WrGreen}
orders the orbits of tuples of labels and uses the group
algebras of their stabilizers. We give the polynomial
version in Section~\ref{sec:middle}.

\subsection{Growth and a polynomial identity}\label{sub:PI}
For a Coxeter system with $S$ finite, a word in $S$ is reduced
if it has minimum length among words for its element. Brink and
Howlett's theorem \cite{BH}, also recalled in \cite{PY}, says
that a finite automaton recognizes the reduced words. We take
an automaton to be a finite directed graph with labelled edges,
an initial state and a set of accepting states. It accepts words
read along paths from the initial state to an accepting state.
The automaton may be taken deterministic by using subsets of
states. For an irreducible infinite nonaffine Coxeter group, the
numbers of elements of length $m$ grow exponentially in the sense
that the upper limit of their $m$th roots exceeds one
\cite[Theorem~B]{Terragni}. Finally every affine cellular algebra
satisfies a polynomial identity \cite[Theorem~4.3(1)]{CKLS}.
Here this means that some nonzero polynomial in noncommuting
variables vanishes on every substitution.
The use of two independent loops through a
state to obtain a free subalgebra is related to
\cite{BelovM}. We give the reduced-word argument for the
Hecke basis in Section~\ref{sec:obstruction}.

\section{A homogeneous affine cellular basis for the polynomial algebra}
\label{sec:wr}

The construction in higher rank uses the positive type $GL$
algebra $\mathcal P_k$ of Section~\ref{sub:bernC}. At $u=1$
this algebra is the crossed product of a polynomial ring by
permutations of the variables. We need a basis that is integral
before specialization and one whose factors can be lifted to
type $\widetilde C$.

\subsection{Decorated tableaux}

For $\la=(\la_1,\ldots,\la_l)\vdash k$ put
\[
    B_\la=\Z[u^{\pm1}][t_1,\ldots,t_l]^{\prod_j S_{m_j(\la)}} ,
\]
where the permutations act on the indices of equal row length.
It is a polynomial ring on the elementary symmetric functions in
each such group of variables. Give $X_i,t_i$ degree one, the
finite generators and $u$ degree zero. Use
$\mathcal P_0=\Z[u^{\pm1}]$.

\begin{theorem}\label{th:pol}
The algebra $\mathcal P_k$ has a homogeneous affine cellular
basis over $\Z[u^{\pm1}]$ for $\#$, in any linear extension of
dominance, smaller partitions first. At $\la$ the coefficient
algebra is $B_\la$ with trivial involution. The column is free
over $B_\la$ of rank $k!/\prod_i\la_i!$, with homogeneous basis
of degree generating polynomial $d_\la(q)$ of
Section~\ref{sub:HL}. In particular this gives an integral
affine cellular basis of $\Z[X_1,\ldots,X_k]\rtimes S_k$
at $u=1$.
\end{theorem}

Fill $\la$ by $1,\ldots,k$ down successive columns, from left
to right. Call the sets of numbers in these columns $J_j$ and
write $C_\la=\prod_j S_{J_j}$ for the group permuting the
numbers within each column. Put
\[
                         E_\la=\sum_{w\in C_\la}u^{\ell(w)}T_w .
\]
It satisfies $T_i E_\la=E_\la T_i=u E_\la$ for adjacent
transpositions in $C_\la$, by pairing terms. A standard tableau
$T$ has increasing rows and columns. Let $\sigma_T$ take the
reference filling to $T$. Decorate $T$ by removing $k,k-1,\ldots,1$
in that order. When removing $a$ from the end of a row of
length $j$, choose
\[
                        0\le e_a<m_j(\text{current shape}).
\]
For a decorated tableau $s=(T,e)$ put
$U_s=X_1^{e_1}\cdots X_k^{e_k}T_{\sigma_T}$.
The generating polynomial for the total decoration degree is
$d_\la(q)$ by the removal rule.

For $b\in B_\la$ we specify a lift $\widetilde b$ symmetric in
each column of variables $X_a$. On the formal alphabet
$t_1,\ldots,t_{\la'_j}$ lift its $h$th elementary function by
\begin{equation}\label{eq:liftcolumn}
             u^{-2(j-1)h}\, e_h(X_a:a\in J_j),
\end{equation}
where $e_h$ here denotes an elementary symmetric polynomial.
To lift the generators for rows of length exactly $j$, divide
the elementary generating series for lengths at least $j$ by
that for lengths at least $j+1$, and take the appropriate
coefficient. This is a polynomial operation, since both
constant terms are one. Use these choices on the algebraically
independent generators and extend multiplicatively. The lift
preserves degrees and commutes with $E_\la$.

\subsection{The evaluation modules}

Let $K$ be any field with a chosen image of $u$ in $K^\times$.
For $\mu\vdash k$ work over $K(t_1,\ldots,t_{\ell(\mu)})$.
Induce from the consecutive row blocks of $\mu$, taking
$T_i=-u^{-1}$ inside each block and giving the $j$th entry
of block $i$ eigenvalue $u^{2(j-1)}t_i$ for its variable.
These define characters by~\eqref{eq:bernA}. Write $\rho_\mu$
for the representation. Its dimension is $k!/\prod_i\mu_i!$
by the Bernstein basis. The following special case of the
seminormal construction, cf.~\cite[Theorem~3.1]{Ram}, is
recorded with the specialization detail we need.

\begin{lemma}\label{lem:shuffle}
The joint eigenlines of the $X_a$ in $\rho_\mu$ are indexed by
words in the row indices with $\mu_i$ occurrences of $i$.
The $j$th occurrence of $i$ has eigenvalue $u^{2(j-1)}t_i$
at its position. In suitable eigenvectors, $T_a$ for two equal
adjacent letters acts by $-u^{-1}$. For distinct letters with
eigenvalues $x,y$, it has diagonal coefficient
$\delta x/(x-y)$ and a nonzero coefficient to the word with
the letters interchanged. The latter depends only on $x,y$
and the order of the two letters.
\end{lemma}
\begin{proof}
Use shortest shuffles of the row word, which preserve the order
within each row. Moving a variable through the shuffle by
\eqref{eq:divdiff} is triangular for Bruhat order and gives
the stated weights on the diagonal. Distinct words have distinct
joint weights. Project the shuffle vector to its own weight,
thus retaining leading coefficient one. For this projection,
for each other word use a position at which the letters differ
and a linear polynomial in its variable which is one at the
desired value and zero at the other value. The product uses
only differences involving \emph{distinct} row indeterminates
as denominators. This construction is valid before specializing
$u$ and after any such specialization.

The relations determine the possible output lines and the
diagonal coefficient. For equal letters the diagonal is
$-u^{-1}$ before specialization, hence afterwards as well.
For an increasing pair of different letters the coefficient
to the swapped word is one by the shuffle leading term.
In the reverse direction it is
$1+d(\delta-d)$, $d=\delta x/(x-y)$, by the quadratic relation.
It is nonzero since $x/y$ is transcendental over $K$.
\end{proof}

\begin{lemma}\label{lem:rankshuffle}
One has $\rho_\mu(E_\la)=0$ unless $\mu\unlhd\la$.
At $\mu=\la$ it has rank one. In the eigenbasis write
$\rho_\la(E_\la)=v w^t$. The vectors
$\rho_\la(U_s)v$ form a field basis as $s$ runs through the
decorated tableaux. So do $\rho_\la(U_s^\#)^t w$.
Furthermore $\rho_\la(\widetilde b)v=bv$.
\end{lemma}
\begin{proof}
Group words by the multiset of letters in each reference column.
If a column has a repeated letter the whole group of words is
killed by $E_\la$. Indeed one word puts the repetitions together,
and the symmetrizer kills it by factoring off $1+u T_i$ on
the right. The other words are generated by the column algebra
by Lemma~\ref{lem:shuffle}. Otherwise the first $h$ letters
in the alphabet occupy at most
$\sum_j\min(h,\la'_j)=\sum_{i\le h}\la_i$ positions. This gives
the dominance assertion.

At equality of shapes, each column of height $r$ must use
$1,\ldots,r$ once each. Its contribution is the regular
representation of its finite Hecke algebra. Indeed the orbit
of the increasing word under the $T_w$ is a basis by triangularity
and the nonzero swap coefficients. The symmetrizer has rank
one in that regular module even when its square is zero.
Its image line has every word coefficient nonzero, by the
eigenvector equations for adjacent swaps. This applies also
to the transpose action. With columns combined, the eigenvalues
in column $j$ are exactly $u^{2(j-1)}t_i$ for $1\le i\le\la'_j$.
This proves the assertion on the lift.

We prove both basis assertions by the same induction, using the
original action or the action $h\mapsto\rho_\la(h^\#)^t$.
For a removable box in a row of length $j$ let $r$ be the last
index of such a row. Group decorated tableaux by this corner
occupied by $k$. If the reference number in the box is $a$,
the permutation first moves that number to the last position,
then acts by the shorter tableau on the first $k-1$ positions.
Lengths add. The moving factor is $T_{k-1}\cdots T_a$.

All columns strictly to the right of column $j$ use only letters
whose rows are longer than $j$. Consequently the final letter
has index at most $r$. To obtain at the last position a letter
$i$ with $\la_i=j$, the moving factor must carry $i$ from position
$a$ through \emph{all} the subsequent positions, choosing the
swap each time. The product of the swap coefficients is nonzero
and independent of the order in each later column. Indeed each
crossed letter has its occurrence number fixed by its column.
On deleting this $i$ and putting the shortened row last among
the formerly equal rows, the remaining column sets are those
of $\la\downarrow j$. The restricted symmetrizer vector is a
nonzero multiple of the shorter one, since it satisfies the
corresponding column eigenvector equations. Within the remaining
word one may retain the original alphabet order when naming
the shortened row. This only changes the normalizations of
the joint eigenvectors. More explicitly, interchanging the
names of two row parameters changes the shuffle normalization
by diagonal rescaling, obtained by starting at the newly ordered
word and making all increasing swap coefficients one. The
coefficients are consistent along reduced words since a pair
crosses once for each inversion.

In a linear relation use the largest $r$ still present.
Contributions with smaller last index have zero projection to
all rows of length $j$. For each $i$ with $\la_i=j$, the
projection of the group under consideration gives the shorter
tableau vectors, multiplied by a common nonzero scalar and by
\[
                          (u^{2(j-1)}t_i)^{e_k}.
\]
The shorter vectors are independent by induction, with variables
renamed as above. For each fixed shorter tableau the coefficients
of the relation thus give a polynomial of degree $<m_j$ vanishing
at $m_j$ distinct field elements. They vanish. Descending through
the groups proves independence. The count is the dimension, since
$d_\la(1)=k!/\prod_i\la_i!$ by the same removal recurrence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pol}]
Use the elements
\begin{equation}\label{eq:pol}
                         U_s\widetilde b E_\la U_t^\#
\end{equation}
for decorated standard tableaux $s,t$ of shape $\la$ and monomials
$b$ in the polynomial generators of $B_\la$. By
Lemma~\ref{lem:rankshuffle} their images at $\la$ are $b$ times
the outer products of two field bases. In a finite relation
evaluate at its last label. All earlier terms vanish there.
Independence of the monomials and the two vector bases give
zero coefficients at this label. Thus we have independence over
every field for every invertible $u$. The Hilbert series of the
list is the left side of~\eqref{eq:hilbert} for $n=k$, since
the coefficient algebra has series $1/b_\la(q)$. The right
side is the Hilbert series of $\mathcal P_k$. In each degree
the square transition determinant therefore avoids every maximal
ideal of $\Z[u^{\pm1}]$ and is a unit.

The span of any initial segment is the intersection of the
kernels of the evaluations at all subsequent labels over the
generic field, by the same last-label argument. It is a two-sided
ideal. In the section for $\la$, left multiplication acts on the
first vector of each outer product. The field coefficients in the
first vector basis are independent of the second index and belong
to $B_\la$ because expansion in~\eqref{eq:pol} exists and is
unique. The lift commutes with $E_\la$, giving the exact flip.
This proves~\eqref{eq:affdef} with split complements.
\end{proof}

\begin{example}\label{ex:poly}
At $u=1$ and $k=2$, the first label $(1,1)$ uses $E=1+(12)$,
the two left factors $1,X_2$ and the coefficient ring
$\Z[t_1+t_2,t_1t_2]$. The last label $(2)$ has the sign action
and $X_1=X_2=t_1$. For $k=3$ at arbitrary $u$ the degree counts are
\[
 \begin{array}{c|c|c}
 \la&d_\la(q)&\text{degrees of the polynomial generators}\\ \hline
 (1,1,1)&(1+q)(1+q+q^2)&1,2,3\\
 (2,1)&2+q&1,1\\
 (3)&1&1
 \end{array}
\]
In the middle row there are two decorations when deleting $2$
from $(1,1)$ after $3$ is removed. The other standard tableau
gives the remaining degree-zero vector.
\end{example}

\section{Affine cellularity in type
\texorpdfstring{$\widetilde C_n$}{affine Cn} at arbitrary parameters}
\label{sec:allC}

We now allow all three parameters to vary independently. We
will use the integral algebra $H_n$ of Section~\ref{sub:bernC}.
The chain constructed here specializes everywhere. The support
conditions governing its compatibility with Kazhdan--Lusztig
coordinates will be determined in Section~\ref{sec:sharp}.

For $m\ge0$ choose a finite cellular basis
$C^\nu_{\alpha\beta}$ of $G_m$ with a total order and write
$d_\nu$ for its column rank. Use the two independent parameters
$u,v_n$. The datum of \cite{DJMathas} recalled in
Section~\ref{sub:bernC} suffices. Thus the chain in this
section does not depend on the type $B$ cell conjectures.
We regard $G_m$ as supported on the last $m$ coordinates.
For $m=0$ use the one-dimensional algebra.

\begin{theorem}\label{th:allC}
The algebra $H_n$ is affine cellular over $\mathcal A$ with its
involution $T_w^*=T_{w^{-1}}$. The labels are triples
\[
 (k,\la,\nu),\qquad 0\le k\le n,\quad
 \la\vdash k,\quad \nu\text{ a label of }G_{n-k}.
\]
Take decreasing $k$, then the order of $\nu$, then increasing
dominance for $\la$ with any fixed linear extension. The
coefficient algebra is $\mathcal A\otimes_{\Z[u^{\pm1}]} B_\la$
with trivial involution. The column rank is
\begin{equation}\label{eq:rankall}
              2^k\binom nk\frac{k!}{\prod_i\la_i!}\,d_\nu .
\end{equation}
The chain and the affine cell presentations specialize under
arbitrary changes of the ground ring.
\end{theorem}

\subsection{The filtration by occurrences of the left end}

Give $T_0$ filtration degree one and $G_n$ degree zero. A
Bernstein monomial $X^\gamma T_w$ has degree
$|\gamma|_1=\sum_i|\gamma_i|$ in this filtration, and the
monomials of degree at most $a$ are a basis of the $a$th filtered
part. Indeed each $X_i^{\pm1}$ has degree at most one by
Section~\ref{sub:bernC}. Conversely $T_0=X_1R_1^{-1}$ and
neither divided difference in~\eqref{eq:divdiff} or~\eqref{eq:bernC}
increases the bound on $|\gamma|_1$. This proves the basis
assertion in both directions.

In the associated graded algebra write $X^\gamma$ also for a
monomial symbol. Products add exponents if the signs agree on
the common support and give zero otherwise. A support is the
set of coordinates with nonzero exponent. Its signed version
records also the signs of those exponents. Put
$\chi_k=(1^k,0^{n-k})$ and let $\mathcal D_k$ consist of the
shortest representatives for $W_0/(S_k\times \mathfrak B_{n-k})$.
Here $\mathfrak B_{n-k}$ is the finite signed permutation group on the
remaining coordinates. Thus $d\mapsto d\chi_k$ identifies
$\mathcal D_k$ with the signed supports of size $k$.

\begin{lemma}\label{lem:cone}
The span of graded monomials with support size at least $k$ is
a two-sided ideal. Modulo supports of larger size a basis at size
$k$ is
\begin{equation}\label{eq:conebasis}
       T_d X^{\chi_k} F\, R_{[k]}^{-1} C^\nu_{\alpha\beta}
                   T_{e^{-1}},
       \qquad d,e\in\mathcal D_k,\quad
                   R_{[k]}=\prod_{i=1}^k R_i ,
\end{equation}
where $F$ ranges over any homogeneous basis of the polynomial
algebra $\mathcal P_k$ extended to $\mathcal A$, and the finite
basis ranges over $G_{n-k}$.
\end{lemma}
\begin{proof}
The support assertion follows from the two divided differences.
Between two positive exponents, or two negative ones, all
intermediate terms keep both positions. When just one exponent
is zero they can add a position. For opposite signs the strict
intermediate terms decrease total degree. The end reflection can
only keep or reverse the sign in top degree. Right multiplication
uses the same formulas or first expands $T_w f$ by them. This
proves the ideal assertion.

The product $R_{[k]}$ is $T_{w_0}T_{w_{0,n-k}}^{-1}$, where
$w_{0,n-k}$ is the longest element on the last coordinates.
Indeed the reflections that negate individual coordinates have
the displayed words for $R_i$, with lengths $2(n-i)+1$ adding
to the length of the product. Hence $R_{[k]}$ is invertible
and commutes with the finite parabolic on $S_k\times \mathfrak B_{n-k}$.
First take the Bernstein basis $F=X^\alpha T_g$.
For the signed support $\chi_k$ the vectors without $T_d$ in
\eqref{eq:conebasis} are a basis, by the finite parabolic
coset decomposition and invertibility of $R_{[k]}$.

On moving $T_d$ past a monomial with signed support $\chi_k$,
the term with signed support $d\chi_k$ is
$X^{d(\chi_k+\alpha)}T_d$, before the remaining finite factors.
Other terms at the same support size have strictly shorter
representatives. To see this, read a reduced expression for
$d$ from right to left. Each suffix $p$ is shortest for its
coset. A step $p\mapsto s p$ increases length and changes the
signed support, so the corresponding simple root pairs positively
with $p\chi_k$. For neighbors this moves a positive entry past
zero, zero past a negative entry, or a positive entry past a
negative one. At the end it changes a positive entry to negative.
In each case~\eqref{eq:divdiff} or~\eqref{eq:bernC} gives the
transported term with factor $T_s$ and no further contribution
to that new support. Any skipped move leaves only a shorter
subword. Thus the diagonal transformations on the finite factors
are invertible, proving the assertion by triangularity. A change
of homogeneous basis for $F$ preserves the result.
\end{proof}

\subsection{Lifts through the finite parabolic}

Put, for $1\le i\le k$,
\[
 Y_i=T_{i-1}\cdots T_1 T_0 T_1\cdots T_{i-1},\qquad
 D_i=T_{i-1}\cdots T_1 T_1\cdots T_{i-1},\qquad
 b_i=Y_i-v_0 .
\]
In particular $D_1=1$. For a set $J$ of indices, a subscript
$J$ denotes the product over $J$ within any one of the four
lists $Y,D,R,b$. Write $[k]=\{1,\ldots,k\}$. Use the empty
product one. The familiar Jucys--Murphy relations in the finite
parabolics, as in \cite[Example~2.16]{MathasSeminormal}, give
commutation within each list. For clarity, in the $Y$ list
$Y_{i+1}=T_iY_iT_i$, with the length-four braid for $Y_i,T_i$
obtained inductively from the end braid. This gives adjacent
commutation, and further conjugating the outer factors gives
all other pairs. Also $T_i$ commutes with $Y_j$ for
$j\ne i,i+1$, and with the sum and product of $Y_i,Y_{i+1}$.
The latter two identities follow by using $T_i^{-1}=T_i-\delta$.
The $D$ list is obtained by putting $T_0=1$ at parameter one
and the $R$ list by reversing the diagram. In particular
$D_{[k]}$ is central in the finite type $A$ algebra on $S_k$.

Define
\begin{equation}\label{eq:pK}
                       p_k=b_{[k]}D_{[k]}^{-1}.
\end{equation}
It is self-adjoint and commutes with both finite factors
$S_k$ and $G_{n-k}$, where commutation with $S_k$ means with
its Hecke generators. In the finite parabolic on nodes
$0,\ldots,k-1$ it belongs to the ideal on which $T_0$ has
eigenvalue $-v_0^{-1}$, since $(T_0+v_0^{-1})b_1=0$.
More precisely $(T_0+v_0^{-1})T_g p_k=0$ for $g\in S_k$.
Its leading symbol is
\begin{equation}\label{eq:psym}
                        X^{\chi_k}R_{[k]}^{-1}.
\end{equation}
Indeed $Y_i R_i=D_i X_i$. In decreasing order of indices the
products on the two sides collect to $Y_{[k]}R_{[k]}$ and
$D_{[k]} X^{\chi_k}$, since $R_j$ commutes with $Y_i$ and
$X_j$ with $D_i$ when $j>i$. This proves~\eqref{eq:psym}.

\begin{lemma}\label{lem:lift}
For a subset $J\subseteq[k]$ of size $h$ there is an element
$A_J$ of filtration degree $h$ with symbol $\prod_{i\in J}X_i$
such that
\[
                        A_J p_k=p_k A_J^* .
\]
It commutes with $G_{n-k}$ and with $T_i$ inside $S_k$ whenever
$i,i+1$ are either both in $J$ or both outside it.
\end{lemma}
\begin{proof}
First take $J$ to be the last $h$ indices of $[k]$ and
$I=[k]\setminus J$. Put
\[
                       A_J=D_J^{-1} b_J R_J .
\]
The same decreasing product as in~\eqref{eq:psym} gives the
symbol. Commutation with the indicated generators follows
from the sums and products just discussed. Since $R_J$ commutes
with $b_I$, we have
\[
 A_J p_k=D_J^{-1} b_{[k]}R_J b_J D_{[k]}^{-1}
        =D_{[k]}^{-1} b_{[k]}R_J b_J D_J^{-1}
        =p_k A_J^* .
\]
The middle equality moves $D_I$ across $b_{[k]}R_J b_J$.
For an arbitrary target subset, use the shortest shuffle $w$
moving the last $h$ positions there in order, and replace $A_J$
by $T_w A_J T_{w^{-1}}$. Each swap moves a selected index to the
left of an unselected one. Relation~\eqref{eq:bernA} proves
the symbol assertion. The commutations follow by the braid
relations, since adjacent positions of the same kind are
consecutive in their original list. The adjoint identity
persists because $p_k$ commutes with the finite type $A$ algebra.
\end{proof}

\subsection{Lifting a whole column of variables}

The $A_{\{i\}}$ need not be treated as commuting variables.
We use a different lift for the symmetric coefficients. For a
column $J_j$ of $\la$ let $I$ be the last $h$ positions of that
column, and $C'$ the subgroup of $C_\la$ preserving $I$.
Use its shortest coset representatives $\mathcal D$ in $C_\la$
and set
\[
           L=\sum_{d\in\mathcal D}u^{\ell(d)}T_d,\qquad
           F_{jh}=u^{-2(j-1)h} L A_I .
\]
Write $E'$ for the symmetrizer of $C'$. We have
$E_\la=L E'=E' L^*$ by length additivity.

\begin{lemma}\label{lem:liftE}
For $P=p_k E_\la$ the following assertions hold.
\begin{enumerate}
\item $F_{jh}P$ is self-adjoint. Its image in any module is
contained in the subspace satisfying the column symmetries
$T_i=u$ for the generators of $C_\la$ and
$(T_0+v_0^{-1})T_g=0$ for all $g\in S_k$ if $k>0$.
\item For any polynomial generator of $B_\la$, use the same
elementary series division as in~\eqref{eq:liftcolumn} with the
$F_{jh}$, writing products in a fixed order. For a monomial $b$
use the product of these expressions, again in a fixed order.
Denote the result by $F_b$. Then $F_bP$ has leading symbol
\[
             \widetilde b E_\la X^{\chi_k}R_{[k]}^{-1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Omitting the power of $u$, the single operator in (1) is
$L A_I p_k E' L^*$. It is fixed by $*$ by Lemma~\ref{lem:lift},
since $A_I$ commutes with $E'$. Moving $E'$ to the left produces
$E_\la$, and moving $p_k$ through $A_I$ puts $p_k$ on the left.
These prove the two symmetry conditions.

For the symbol calculation let $X_I=\prod_{i\in I}X_i$.
Each interchange in a shortest shuffle moves a selected place
to the left. Hence $T_d X_I=X_{d I} T_{d^{-1}}^{-1}$ by
\eqref{eq:bernA}. On the symmetrizer this last finite factor
acts by $u^{-\ell(d)}$. Consequently
$L X_I E_\la=e_h(X_a:a\in J_j) E_\la$. Every resulting
elementary function commutes with all the finite column
operators and all the $X_i$. Thus the same calculation, starting
on the right, works for any ordered product. Formula~\eqref{eq:psym}
gives the asserted symbol.
\end{proof}

For a decorated tableau $s=(T,e)$ now put
\[
       V_s=A_{\{1\}}^{e_1}\cdots A_{\{k\}}^{e_k}T_{\sigma_T}.
\]
Its symbol is $U_s$. Consider the list in $H_n$
\begin{equation}\label{eq:alllist}
       T_d V_s F_b\, p_k E_\la\, C^\nu_{\alpha\beta}
                           V_t^* T_{e^{-1}} .
\end{equation}
Here $d,e\in\mathcal D_k$, $s,t$ run through the decorated tableaux
and $b$ through the monomials as in~\eqref{eq:pol}. For $k=0$
take all the empty factors to be one. The finite basis commutes
with the middle expressions, including $V_s,V_t^*$.

\begin{lemma}\label{lem:listbasis}
The list~\eqref{eq:alllist} is an $\mathcal A$-basis of $H_n$.
\end{lemma}
\begin{proof}
Move the factors of $V_t^*$ across $p_k$ by
Lemma~\ref{lem:lift} and commutation for the finite generators.
In the leading symbols this replaces the right factor by $U_t^\#$
on the left of $X^{\chi_k}R_{[k]}^{-1}$. More explicitly, in
degree $k+1$ one has
\[
 X^{\chi_k} R_{[k]}^{-1} X_i^*
       = X_i X^{\chi_k} R_{[k]}^{-1}\qquad(i\le k)
\]
by~\eqref{eq:Xstar} and the factorization of $R_{[k]}$.
Together with Lemma~\ref{lem:liftE} this gives~\eqref{eq:conebasis}
with $F=U_s\widetilde b E_\la U_t^\#$. Theorem~\ref{th:pol}
and Lemma~\ref{lem:cone} give a basis in each support quotient
in each degree. Lifting first through the finite support
filtration and then through the increasing degree filtration
proves the assertion.
\end{proof}

\subsection{Testing the labels by induction}

Write $\mathcal K=\Frac(\mathcal A)$. For a triple $(k,\la,\nu)$
take independent indeterminates $z_1,\ldots,z_{\ell(\la)}$ over
$\mathcal K$. We use a representation $M(k,\la,\nu)$ over the
resulting function field. Induce from the Bernstein subalgebra
of Section~\ref{sub:bernC} for the consecutive blocks of lengths
$\la_1,\ldots,\la_l$ and the final $m=n-k$ coordinates. On each
type $GL$ block use the row character from
Lemma~\ref{lem:shuffle} with $t_i=z_i$. On the last $m$
coordinates use the cell module of $G_m$ for $\nu$, setting
its new left generator $X_{k+1}R_{k+1}^{-1}$ equal to $v_0$
when $m>0$. The end braid of order four permits this substitution.
For $m=1$ there is no end braid. These modules have the ranks
in~\eqref{eq:rankall}. Their coset bases and matrices are defined
at $v_0=u=v_n=1$.

For $0\le j\le n$ let $W_j^-$ in a module denote the subspace
on which the parabolic on nodes $0,\ldots,j-1$ acts through
the quotient $T_0=-v_0^{-1}$. In other words it is the common
kernel of $(T_0+v_0^{-1})T_g$ for $g\in S_j$. Use the whole
module for $j=0$. This subspace is stable under the parabolic,
since it is stable under the type $A$ part and $T_0$ acts by a
scalar there. Over the generic field it is the image of $p_j$,
by~\eqref{eq:pK}. Indeed on the quotient the factors
$Y_i-v_0$ become $-v_0^{-1}D_i-v_0$, invertible generically
since each becomes $-2$ at parameters one.

\begin{lemma}\label{lem:finitebranch}
In $M(k,\la,\nu)$ one has $W_j^-=0$ for $j>k$.
As a module for the finite Hecke algebras of $S_k$ and $G_m$,
$W_k^-$ is the outer tensor product of the module induced from
the sign characters of $S_{\la_1}\times\cdots\times S_{\la_l}$
and the cell module of $G_m$ for $\nu$. In particular the
column-symmetric part $E_\la W_k^-$ consists of one copy of
that cell module.
\end{lemma}
\begin{proof}
These are finite restriction multiplicities. The projection onto
the sum of the finite simple summands with $T_0=-v_0^{-1}$
can also be seen directly. In the quotient onto the type $A$
algebra the image of $p_j$ is a central unit near parameters one.
Multiplication by its inverse, lifted from the type $A$ part,
turns $p_j$ into an idempotent, since $p_j$ is already killed
on both sides by the kernel of that quotient. The resulting
idempotent is defined at parameters one and commutes with both
finite factors. We may therefore compute the multiplicities
there by deformation as in Section~\ref{sub:bernC}.

At parameters one the induction has a basis indexed by placing
$k$ signed letters with row counts $\la_i$ in $n$ places,
with the residual cell module on the complementary positions.
This is the ordinary coset basis. The translations on the signed
letters have eigenvalues $z_i$ and $z_i^{-1}$. In a residual
position the affine reflection obtained by conjugating $s_0$
by a coordinate permutation acts as $+1$, since the residual
left generator was set equal to one. In a signed position it
exchanges the two signs, with reciprocal factors $z_i^{\pm1}$.
Consequently requiring the eigenvalue $-1$ in the first $j$
positions is impossible for $j>k$. For $j=k$ all the letters
must occupy the first $k$ positions. In each sign pair there
is a single negative eigenline. Their tensor products for the
different row words are permuted with the inducing signs by
$S_k$, and the last $m$ coordinates carry the indicated module.
This proves the first two assertions. The last follows by the
column calculation of Lemma~\ref{lem:rankshuffle} on the
finite induced module.
\end{proof}

\roomfor{4}
\begin{lemma}\label{lem:detectC}
In $M(k,\la,\nu)$ all elements of~\eqref{eq:alllist} of
strictly earlier labels vanish. For the current label their
matrices are
\begin{equation}\label{eq:detectC}
                f_b\, l_{d,s,\alpha} r_{e,t,\beta}^{\,t},
\end{equation}
where the left and right vectors each form a field basis.
The assignment $b\mapsto f_b$ extends to an injective
$\mathcal A$-algebra map from the displayed coefficient algebra
of Theorem~\ref{th:allC} into the function field.
\end{lemma}
\begin{proof}
A larger first index gives zero by Lemma~\ref{lem:finitebranch}.
At the same $k$, an earlier finite label kills the residual
module on $W_k^-$. An earlier partition kills its type $A$
factor by Lemma~\ref{lem:rankshuffle}. These give the asserted
vanishings, since $p_k$ commutes with the finite factors.

For the current label, $P=p_kE_\la$ maps onto a single copy
of the simple residual module. It is invertible on that image,
since $p_k$ is invertible on $W_k^-$ and the symmetrizer has
nonzero square scalar generically. For $k=0$ the same statement
uses $P=1$. By Lemma~\ref{lem:liftE}, each $F_{jh}$ preserves
this image and commutes with the residual algebra. Hence
$F_{jh}P=f_{jh}P$ for a scalar. Using the chosen expressions
for the polynomial generators and then multiplying gives
$F_bP=f_b P$. The same scalars occur with reversed products,
by the self-adjointness in Lemma~\ref{lem:liftE}.
On the residual copy the basis $C^\nu_{\alpha\beta}$ acts
by outer products of two bases, by~\eqref{eq:GL} and generic
semisimplicity. Composing with $P$ and the outside factors
gives~\eqref{eq:detectC}.

We check both independence assertions at parameters one. The
scalars are regular there, since an entry of $P$ is nonzero
there and the corresponding entry of $F_{jh}P$ gives the ratio.
On the negative eigenline in a position of color $i$, put
$y_i=z_i+z_i^{-1}$. At parameters one, $Y_a$ acts as the
affine reflection in position $a$ and $R_a$ as the ordinary
sign change. Thus
\[
         (Y_a-1)R_a=X_a-R_a
                  \quad\text{acts by }y_i
\]
on that line. Indeed $Y_a=X_a R_a$ and $Y_a=-1$ on the
line. The shuffles defining $A_I$ simply transport the product
of these operators to its specified positions. On the
column-symmetric vector the sum over shuffles in $F_{jh}$
therefore gives the elementary function in
$y_1,\ldots,y_{\la'_j}$. The lifted generators give the
elementary functions in groups of the $y_i$ of equal row length.
These are algebraically independent. For precision, any finite
set of their distinct monomials remains linearly independent
over $\mathcal K$ before specialization. Clear a common
denominator in the $z_i$ nonzero at parameters one, and take a
nonzero maximal minor of their polynomial coefficient vectors
there. This proves injectivity.

Inside $W_k^-$ the vectors obtained with $V_s$ at parameters
one are precisely the vectors of Lemma~\ref{lem:rankshuffle}
at $u=1$ with $t_i=y_i$, tensored with the residual basis.
Thus they are a basis of $W_k^-$. Applying $T_d$ moves these
vectors to arbitrary sets of positions and makes independent
choices of sign change there. For each individual position its
negative eigenline and its ordinary sign change span the two
sign coordinates, since $z_i^2\ne1$. Their tensor products,
over all choices of positions, give a basis of the whole
induced module. For the row vectors one applies the same
argument to the dual representation through $*$. At parameters
one this replaces $z_i$ by $z_i^{-1}$, and uses the dual
residual basis. In particular the row vectors also span.
Equivalently, the matrices in~\eqref{eq:detectC} for $b=1$
are linearly independent at parameters one. Their determinant
remains nonzero over the generic field, proving the two field
basis assertions without choosing any rational normalizations
at the special point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:allC}]
By Lemmas~\ref{lem:listbasis} and~\ref{lem:detectC}, the integral
span of each initial segment of labels is the intersection
inside $H_n$ of the kernels of all the later test representations.
Indeed any nonzero coefficient at a last offending label is
detected by its independent outer products and the injective
coefficient map. This proves the ideal property.

For the involution, let $F_1,\ldots,F_d$ denote any of the
elementary factors $F_{jh}$. Lemma~\ref{lem:liftE} gives
$P F_i^*=F_iP$. Thus
\[
   (F_1\cdots F_d P)^*=P F_d^*\cdots F_1^*
                         =F_d\cdots F_1 P .
\]
On the current test module the factors act by scalars on $\im P$,
so the last product acts just as $F_1\cdots F_d P$ does.
By linearity this applies to each chosen lift $F_b$.
It follows that the adjoint of~\eqref{eq:alllist} at its label
is obtained by interchanging $(d,s,\alpha)$ and $(e,t,\beta)$.
At later labels it vanishes, since the adjoint still has
$P C^\nu_{\beta\alpha}$ as a factor. Hence $*$ preserves the
chain and gives exactly the flip on every section.

In~\eqref{eq:detectC} the matrices of an element of $H_n$ on
the first field basis have entries in the image of the coefficient
algebra. As for~\eqref{eq:pol}, this follows by expanding the
product with a list element with $b=1$ in the integral basis
and using uniqueness on evaluation. They are independent of
the second index and give a left action on a free column over
that coefficient algebra. Other monomials multiply the same
matrices by their scalars. The right action is determined by
the flip. These are the isomorphisms in~\eqref{eq:affdef}.

Lift the flip at each step by the skew-element argument of
Section~\ref{sub:aff} over the torsion-free ring $\mathcal A$.
The lifted monomial bases
give $*$-stable split complements. This proves affine cellularity
and shows why no specialization of the construction requires
a denominator in any parameter.
\end{proof}

\begin{example}[The labels in rank two]
Let $n=2$. For $k=2$ the two column ranks are $8$ and $4$.
Their coefficient algebras are symmetric polynomials in two
variables and polynomials in one variable. For $k=1$ the two
labels of $G_1$ give columns of rank four over a one-variable
polynomial ring. For $k=0$ we recover the finite algebra $G_2$
on the right two nodes, of type $B_2$, with column ranks
$1,1,1,1,2$ in some order. The quotient at $k=0$ sets
$T_0=v_0$. These ranks describe the specialization of the universal chain.
Section~\ref{sec:aff} gives a chamber-dependent refinement of the
actual rank-two cells.
\end{example}

\begin{example}[One elementary lift]
For $k=2$, $\la=(1,1)$, the only column contains $\{1,2\}$.
Its degree-one lift before multiplication by $P$ is
\[
           F_{11}=(1+uT_1)D_2^{-1}(Y_2-v_0) R_2 .
\]
On multiplying by $P$, the two terms give $X_2$ and $X_1$
in the polynomial factor of the symbol. The degree-two
coefficient uses $D_{[2]}^{-1}b_{[2]}R_{[2]}$.
These formulas also apply when $u+u^{-1}=0$, in which case
the nonzero symmetrizer $1+uT_1$ has square zero.
\end{example}

\section{Sharp walls for the support filtration in affine type
\texorpdfstring{$C$}{C}}\label{sec:sharp}

In this section a specific grouping of the labels in
Theorem~\ref{th:allC} will be compared with the actual
Kazhdan--Lusztig basis. For $w=t_\eta v$, $v\in W_0$, define
\[
 r(w)=|\{i:\eta_i\ne0\}|,\qquad
 \epsilon(w)=(\operatorname{sgn}\eta_i)_{1\le i\le n}.
\]
Then $r(w^{-1})=r(w)$. Write $I_r$ for the span in
\eqref{eq:alllist} of the labels with $k\ge r$, and put
$I_{n+1}=0$.

\begin{theorem}[The support filtration]\label{th:sharp}
At weights $c,a,\ldots,a,b$ with $a,b\ge0$ and
\begin{equation}\label{eq:boundC}
                         c>b+2(n-1)a,
\end{equation}
one has
\begin{equation}\label{eq:supportKL}
     I_r=H_n p_r H_n
        =\bigoplus_{r(w)\ge r} A c_w,\qquad 0\le r\le n .
\end{equation}
Here $A=\Z[\Gamma]$ and $H_n,p_r,I_r$ denote the specializations
at the given weight. Consequently $r(w)$ is constant on each
two-sided cell. The vector $\epsilon(w^{-1})$ is constant on
each left cell, and $\epsilon(w)$ on each right cell.
For $a,b,c>0$, condition~\eqref{eq:boundC} is necessary already
for $I_1$ to be spanned by a subset of the Kazhdan--Lusztig
basis. At equality a two-sided cell contains elements of both
support sizes zero and one.
\end{theorem}

We track the finite residual group as well, for the comparison
with the middle wall in Section~\ref{sec:middle}.
We first isolate two properties of the algebraic filtration
which do not use inequalities on parameters.

\subsection{The residual finite algebra}\label{sub:res}

Use $G=G_{n-r}$ on the last $n-r$ coordinates and work first over
$\mathcal A$. In~\eqref{eq:alllist} with $k=r$ allow an arbitrary
element $g\in G$ in place of $C^\nu_{\alpha\beta}$. Write
$M_{d,s;e,t}^{\la}(b,g)$ for its class in $I_r/I_{r+1}$, extending
linearly from monomials $b$.

\begin{lemma}\label{lem:res}
The equality $I_r=H_n p_r H_n$ holds already over $\mathcal A$.
Modulo $I_{r+1}$ put $L=H_n p_r$. Then
\begin{equation}\label{eq:Lcol}
 I_r/I_{r+1}=\bigoplus_{e\in\mathcal D_r} L T_{e^{-1}},
\end{equation}
where the summand for $e$ has the basis with that index in
\eqref{eq:alllist}. In particular $L$ is free as a right
$G$-module with the list at $e=1,g=1$ as basis.
For a two-sided ideal $J$ of $G$, the subspace with entries in
$J$ is a subbimodule. After specializing the parameters to any
weight, the finite datum in Theorem~\ref{th:allC} may be replaced
by any cellular datum of the specialized $G$ for the same
involution.
\end{lemma}

\begin{proof}
The factors of $b_{[r]}$ occur in $b_{[j]}$ for $j\ge r$, so
$I_r\subset H_n p_r H_n$. Conversely $p_r$ kills every test
module with $k<r$ by Lemma~\ref{lem:finitebranch}. The kernel
description in the proof of Theorem~\ref{th:allC} gives equality.

The list with $e=1$ belongs to $L$, since $p_r V_t^*$ can be
written as a left multiple of $p_r$ by Lemma~\ref{lem:lift}.
To prove the reverse inclusion, evaluate at all $M(r,\la,\nu)$.
In each such module, the row spaces of $p_r T_{e^{-1}}$ form
a direct sum. Indeed the row vectors of~\eqref{eq:detectC} for
each $e$ lie in that row space, their union is a basis, and
their number for this $e$ is $\rank p_r$ by
Lemma~\ref{lem:finitebranch}. Thus a sum of elements from
$L T_{e^{-1}}$ which vanishes on all these tests has every
summand zero on all these tests, hence zero modulo $I_{r+1}$.
The list spans the quotient and each group with fixed $e$
lies in the corresponding summand. This proves~\eqref{eq:Lcol}.
At $e=1$ the factor $g$ moves to the right, which proves
freeness over $G$.

For the assertion on $J$, the span in question is
$\bigoplus_e (L J)T_{e^{-1}}$, stable on the left. Under $*$
it maps into the corresponding span for $J^*$. In fact the
adjoint of the middle expression $V_s F_b p_r E_\la V_t^*$
is a left multiple of $p_r$. This follows by passing $p_r$
through the factors in reverse order by Lemma~\ref{lem:lift}
and the commutation with the type $A$ generators. The residual
element commutes with that expression. This proves the claim
by applying $*$ twice. These arguments use split bases and
apply also to new ideals $J$ after specialization.

Here are details which justify changing the datum. First filter
at fixed $r$ by $\la$ alone, allowing all finite entries.
This is an ideal filtration by the same kernel argument, since
all earlier partitions kill every later test at that $r$,
independently of the finite label. On the section for $\la$
the matrices with entries in
\[
                   B_{\la,\mathcal A}\otimes_{\mathcal A}G,
       \qquad B_{\la,\mathcal A}
                    =\mathcal A\otimes_{\Z[u^{\pm1}]} B_\la ,
\]
have row and column indices $(d,s)$ and $(e,t)$.
The involution is transpose with the involution of $G$, and
the left action is by matrices over this entry algebra.

To verify the last sentence evaluate at the tests for this
$\la$ and every $\nu$. In place of the two bases of the
residual rank-one matrices in~\eqref{eq:detectC}, use the
ordinary matrices $\rho_\nu(g)$ on the residual module.
Each entry $b\otimes g$ then maps to $f_b\rho_\nu(g)$ between
the corresponding copies of that module, with fixed invertible
changes of the outside row and column bases. The family of
entry maps is jointly injective. Indeed the monomials have
independent scalar images for each $\nu$ by
Lemma~\ref{lem:detectC}, and the generic finite representations
together are faithful. The adjoint computation for $F_bP$
therefore gives the asserted involution. Multiplying the entries
with $b=g=1$ on the left determines the left action over the
entry algebra. Multiplication on other entries follows by
ordinary matrix multiplication in each test and joint
injectivity. These identities specialize.

Now take a cellular basis of the specialized residual algebra.
At fixed $\la$, its triangularity gives the column rule with
that basis. One can take the finite label first, since for each
initial finite ideal $J$ the full span with entries in $J$ is
a subbimodule. The intersection with any initial partition
span is exactly the span with both restrictions, by the list
basis. The flip lifts as in Theorem~\ref{th:allC}, over the
torsion-free parameter ring. This proves the lemma.
\end{proof}

\subsection{A basis close to the standard basis}

For the length and degree estimates we work before applying
$\dagger$, so the desired basis is $C_w$. Write
$I_r^\circ=I_r^\dagger$ and $L^\circ=L^\dagger$.
Let $S_r$ permute the first $r$ indices, with longest element
$w_A$. Put
\[
       \pi_r=T_{w_A}^{-1}\prod_{i=1}^r(Y_i+v_0^{-1}).
\]
Since $Y_i^\dagger=-Y_i^{-1}$ and $\ol{Y_i}=Y_i^{-1}$, this
element generates $I_r^\circ$ as two-sided ideal and $L^\circ$
as left ideal modulo $I_{r+1}^\circ$. Both are bar-stable.
Indeed $b_i^\dagger=-v_0Y_i^{-1}(Y_i+v_0^{-1})$ and the
product in $\pi_r$ commutes with the finite type $A$ algebra.
The extra factors in taking the bar are units. For $r=0$ use
$\pi_0=1$.

For $J\subseteq[r]$ let $\tau_J$ be the product of the reflections
$x_i\mapsto1-x_i$ for $i\in J$. The word for $Y_J$ is reduced
and gives $T_{\tau_J}$. This follows from the sign-change lengths
$2i-1$ in the left finite parabolic, just as for $R_{[k]}$
in Lemma~\ref{lem:cone}. Write
\[
           \tau_J=a_J g_J,\quad a_J\in S_r,\quad
                  g_J\text{ shortest in }S_r\tau_J .
\]
On the fundamental alcove $g_J$ lists first the reflected
coordinates in reverse index order and then the others in their
original order. Sorting the coordinates gives
$\ell(a_J)=\sum_{i\in J}(i-1)$. For $J=[r]$ write $g_r=g_{[r]}$.
Thus $g_r$ reverses and reflects the first $r$ coordinates.

Each $w$ with $r(w)=r$ has a unique expression
\begin{equation}\label{eq:normalC}
       w=d\, z\,g_r\, y\, e^{-1},\qquad
       z=t_\mu \sigma,\quad \mu\in\Z_{\ge0}^r,\quad
       \sigma\in S_r,\quad y\in \mathfrak B_{n-r},\quad d,e\in\mathcal D_r .
\end{equation}
Here $\mu$ is extended by zeros. Indeed $d\chi_r=\epsilon(w)$
and $e\chi_r=\epsilon(w^{-1})$. After removing these outside
factors the first $r$ translation entries are positive, and
the linear part on them is a permutation with all signs
negative. This gives $z$ and the independent residual element
$y$ on the other coordinates. Call $y=y(w)$ the residual element.
In particular $y(w^{-1})=y(w)^{-1}$.

\begin{lemma}\label{lem:negC}
The expression~\eqref{eq:normalC} is length-additive in its
five indicated factors. Define
\[
       B_w=T_d T_z\pi_r T_y T_{e^{-1}} .
\]
With $\ell_0(w)=\sum_i|\eta_i|$ for $w=t_\eta v$, one has
\begin{equation}\label{eq:negC}
 B_w=T_w+\sum_{q=1}^r v_0^{-q}
        \sum_{\ell_0(x)=\ell_0(w)-q} h_{q,x}T_x ,
 \qquad h_{q,x}\in\Z[u^{\pm1},v_n^{\pm1}].
\end{equation}
At any $a,b\ge0$, the degrees of $h_{q,x}$ are at most
$q(b+2(n-1)a)$.
\end{lemma}

\begin{proof}
For $|J|=r-q$ the corresponding term in the expansion of
$\pi_r$, apart from $v_0^{-q}$, is
\[
 T_{w_A}^{-1}Y_J=T_{a_J^{-1}w_A}^{-1}T_{g_J},
 \qquad \ell(a_J^{-1}w_A)=\sum_{i\notin J}(i-1)\le q(r-1).
\]
Multiplying $T_z$ by the inverse finite factor gives terms
$T_{z'}$, $z'=t_\mu\sigma'$ with $\sigma'\in S_r$. Each
multiplication by a simple inverse can cost at most $a$ in
degree, by the quadratic relation. The cost so far is at most
$q(r-1)a$. When $q=0$ the inverse factor is one.

For every such $z'$ the product $T_{z'} T_{g_J}$ is length-additive.
The first $r$ coordinates of $(z')^{-1}\mathscr A_0$ are all
less than $1/2$. Thus the right parabolic factor of $z'$ on
$0,\ldots,r-1$ belongs to $S_r$ by Section~\ref{sub:alc},
and $g_J$ is shortest on the left for $S_r$. The residual
$T_y$ is on a separate block and adds its length. Put
$z''=z'g_J y$. On $z''\mathscr A_0$ the first $r$ coordinates
are positive and larger than the absolute values of the
remaining coordinates. Hence the left parabolic factor in
$W_0$ belongs to $P=S_r\times \mathfrak B_{n-r}$, by the same root
test. Multiplication on the left by $T_d$ therefore adds
length.

It remains to multiply by $T_{e^{-1}}$. Invert the group
elements and put $v=(d z'')^{-1}$. Factor $v=j f v'$ where
$j\in P$, $f\in W_0$ is shortest in $P f$, and $v'$ is
shortest in $W_0 v$. Then
\[
                   T_e T_v=T_{e j} T_f T_{v'}.
\]
Consequently the extra degree is at most the weight of $f$.
This bound involves only the roots outside $P$ which are
negative on $v\mathscr A_0$. For every $i\in J$ the $i$th
coordinate there exceeds $1/2$. Indeed $d^{-1}$ first gives
signed coordinates of absolute value less than $1/2$, the
inverse of $z'$ subtracts nonnegative integers and permutes,
and $g_J^{-1}$ reflects the indicated entries. Coordinates
beyond $r$ have absolute value less than $1/2$. The only
roots outside $P$ which can be negative are therefore
\[
\begin{array}{ll}
 x_i & i\in[r]\setminus J,\\
 x_i\pm x_h & i\in[r]\setminus J,\quad h>r,\\
 x_i+x_j & i<j\le r,\quad \{i,j\}\not\subseteq J .
\end{array}
\]
There are at most $q$ roots of weight $b$ and at most
$2q(n-r)+q(r-1)$ of weight $a$. Adding the first cost gives
the asserted bound. When $q=0$ the root count is zero, so
$f=1$ and the last multiplication is length-additive as well.

All the terms at fixed $J$ have $\ell_0=|\mu|_1+|J|$.
Indeed $z'g_J$ adds $|J|$ positive unit translations to
$\mu$ and finite multiplication on either side preserves
the sum of absolute values. This gives~\eqref{eq:negC}.
\end{proof}

\subsection{A sharper estimate in the quotient}\label{sub:quotC}

For the whole chain, the degree bound in Lemma~\ref{lem:negC}
will suffice. To distinguish its individual terms we estimate
the coefficients after passing to a quotient. Fix $1\le r\le n$
and put
\[
                     M_r=b+(2n-r-1)a .
\]
Write $\mathcal F_j$ for the span of the $T_w$ with
$\ell_0(w)\le j$ and use $\mathcal F_j=0$ for $j<0$.
This is also the span of the corresponding $C_w$, or of the
corresponding $c_w$, by Bruhat triangularity. The bar and
$\dagger$ preserve this filtration.

For now work with independent parameters. The $B_w$ with
$r(w)\ge r$ form a basis of $I_r^\circ$ over $\mathcal A$.
Indeed the full list is triangular by~\eqref{eq:negC} and the
indicated subset lies in that ideal. In each $\mathcal F_j$
it has exactly the required rank. To see this, Lemmas~\ref{lem:cone}
and~\ref{lem:listbasis} count the filtered basis of $I_r$ by
the monomials $X^\eta T_v$ of support size at least $r$.
The map $\dagger$ preserves the filtration in both directions.
The ranks in each $\mathcal F_j$ are finite, and the span
of the indicated $B_w$ is a direct summand of the ambient free
module. Equality follows over the ring, and persists on
specialization.

Let $[\,\cdot\,]_r$ denote the class modulo $I_r^\circ$.
The $[T_x]_r$ with $r(x)<r$ form a basis by elimination using
the $B_w$. Write $\eta(w)$ for the translation vector in
$w=t_{\eta(w)}v$. For vectors $\xi,\eta$ write $\xi\sqsubseteq\eta$
if each $\xi_i$ lies between $0$ and $\eta_i$, including the
endpoints. Normalize the standard basis by
\[
 D(w)=v_0^{\ell_0(w)}T_w,\qquad
 [D(w)]_r=\sum_{r(x)<r}P(w,x)[D(x)]_r .
\]
The notation $D(w)$ is local and distinct from the finite
elements $D_i$. Set $P(w,x)=0$ when $r(x)\ge r$.

\begin{lemma}[The quotient coefficients]\label{lem:quotC}
The coefficients $P(w,x)$ belong to $\Z[u^{\pm1},v_n^{\pm1}]$.
For $P(w,x)\ne0$ one has
\begin{equation}\label{eq:shrink}
 \eta(x)\sqsubseteq\eta(w),\qquad
 \eta(x^{-1})\sqsubseteq\eta(w^{-1}).
\end{equation}
At weights $a,b\ge0$ their degrees satisfy
\begin{equation}\label{eq:quotbound}
       \deg P(w,x)\ \le\ (\ell_0(w)-\ell_0(x))M_r .
\end{equation}
\end{lemma}

\begin{proof}
The factor $v_0^{-q}$ in~\eqref{eq:negC} disappears under the
normalization. In that calculation, if $s=r(w)$, the vector
before applying $d$ changes from $\mu+\chi_s$ to $\mu$ plus
a zero-one vector on the first $s$ coordinates. Applying the
same signed permutation $d$ preserves the relation
$\sqsubseteq$. Right multiplication by finite generators does
not change the translation vector of any term. Thus the
elimination strictly reduces $\ell_0$ at each substitution
and gives the first inclusion in~\eqref{eq:shrink}. Applying $*$
gives the second.

Two recurrences give the degree estimate. For a finite simple
reflection $s$ put $\delta_s=v_s-v_s^{-1}$, where $v_s=u$ or
$v_n$. Comparing the coefficient of $[D(sx)]_r$ under left
multiplication by $T_s$, for $r(x)<r$, gives
\begin{equation}\label{eq:swapC}
 P(w,x)=P(sw,sx)+
    \big({\bf1}_{sw<w}-{\bf1}_{sx>x}\big)\delta_s P(w,sx).
\end{equation}
If the second term occurs, $w,x$ have the same descent status
at $s$. Comparison at $[D(x)]_r$ then gives $P(w,sx)=P(sw,x)$,
so we may choose either expression for this term.

Suppose next that $\eta_1(w)>0$ and $\eta_1(x)=0$. Then
$s_0w<w$ and $s_0x>x$. In the normalized basis, with $Q=v_0^2$,
\[
 D(s_0)D(z)=
 \begin{cases}
 D(s_0z)&s_0z>z,\\
 QD(s_0z)+(Q-1)D(z)&s_0z<z.
 \end{cases}
\]
For a quotient basis element $[D(z)]_r$, a left descent at
$s_0$ implies $\eta_1(z)\ge1$ by the alcove test. The first
coordinate changes to $1-\eta_1(z)$, so
$r(s_0z)\le r(z)<r$. Thus a descent creates no further
reduction. An ascent has no factor $Q$, and its reduction
is independent of $v_0$. Comparing the coefficient of
$Q[D(x)]_r$ by multiplying first and by reducing first gives
$P(s_0w,x)+P(w,x)=P(w,s_0x)$, or equivalently
\begin{equation}\label{eq:endC}
               P(w,x)=P(w,s_0x)-P(s_0w,x).
\end{equation}
In particular an ascent term reduced after multiplication cannot
contribute to this coefficient. The convention for $r(s_0x)\ge r$
is used here.

Induct on $q=\ell_0(w)-\ell_0(x)$. For $r(w)<r$ the matrix is
the identity, and otherwise a nonzero coefficient has $q>0$.
In~\eqref{eq:endC} the difference drops by one in both terms.
We show that it costs at most $M_r$ in degree to reach pairs
to which this recurrence applies.

Record the pairs of coordinates $(\eta_i(w),\eta_i(x))$.
Discard a term as soon as it violates~\eqref{eq:shrink}.
There is a position with first entry nonzero and second entry
zero, since $r(w)\ge r>r(x)$. In the following description a
pair $(+,0)$ or $(-,0)$ specifies just the two signs.
A simultaneous interchange in~\eqref{eq:swapC} costs zero.
A single interchange in either vector costs at most $a$.

If there is a pair $(+,0)$, move such a pair to position one.
For the single interchange term, if the preceding first entry
is positive, interchange the second entries. Otherwise interchange
the first entries. This gives $(+,0)$ at the preceding position
or a zero coefficient. In particular a preceding pair $(-,-)$
allows no single interchange, since it would produce opposite
nonzero signs. The total cost is at most $(n-1)a$.

Otherwise take the rightmost pair $(-,0)$, say at $i$. Every
pair to its right has two positive entries, two negative entries
or two zeros. Move $(-,0)$ to the last position. In a single
interchange with $(-,-)$ interchange the second entries, and
with $(0,0)$ interchange the first. With $(+,+)$ the single
term vanishes by~\eqref{eq:shrink}. Thus in each surviving
term the pair being moved is still $(-,0)$ and the signs of
the pairs passed are unchanged. Use~\eqref{eq:swapC} at $s_n$,
choosing to change the first vector in the single term.
The last pair becomes $(+,0)$ at cost at most $b$.
Now move it to position one as above. Each nonzero pair
originally to the right of $i$ costs at most $a$ for the
two passages together. For a positive pair the outward passage
was free, and for a negative pair the return is free.
There are at least $r-i$ such pairs if $i<r$. Hence at most
\[
      2(n-i)+(i-1)-\max(0,r-i)\ \le\ 2n-r-1
\]
interchanges can contribute to degree. This proves the cost
bound. Applying~\eqref{eq:endC} and the induction hypothesis
proves~\eqref{eq:quotbound}.
\end{proof}

\begin{example}
Let $n=4$, $r=3$. Suppose the signs of $\eta(w)$ are
$(-,+,0,-)$ and those of $\eta(x)$ are $(0,+,0,-)$.
The first pair moves right across a positive pair, a zero
pair and a negative pair, then returns after a sign change.
Only one passage across each nonzero pair and at most two
across the zero pair can contribute. The resulting cost is
at most $b+4a=M_3$.
\end{example}

\subsection{The residual cells at the individual bound}

Let $P=S_r\times \mathfrak B_{n-r}$ in $W_0$ and $G=G_{n-r}$.
For $w$ of support size $r$ write $d(w),e(w)$ for the two
outside representatives in~\eqref{eq:normalC}. Write $\omega(f)$
for the weight of a finite element $f$. Order $\mathcal D_r$
by nondecreasing weight, breaking ties by a linear extension of
Bruhat order. This is a linear extension of Bruhat order since
the weights are nonnegative. From now on put $M_0=M_1$.

\begin{lemma}\label{lem:resKL}
Let $0\le r\le n$, $a,b\ge0$ and $c>M_r$.
Then $I_r^\circ$ has basis the $C_w$ with $r(w)\ge r$.
In $I_r^\circ/I_{r+1}^\circ$ the following coordinate spans in
the $C_w$-basis, for $r(w)=r$, have the indicated properties.
\begin{enumerate}
\item For a two-sided lower set $U$ in $\mathfrak B_{n-r}$ the span
with $y(w)\in U$ is a subbimodule. It is the finite-entry
subspace of Lemma~\ref{lem:res} in the undaggered convention,
for the ideal with basis $\{C_y:y\in U\}$.
\item Take all terms at earlier $e$ and, at the next $e$, all
terms with $y(w)$ in a left lower set of $\mathfrak B_{n-r}$. This is
a left submodule.
\end{enumerate}
\end{lemma}

\begin{proof}
We use triangularity for the lexicographic order on
$(\ell_0,\ell)$. If a basis consists of $T_w$ plus terms of
strictly negative degree on smaller indices, every bar-stable
span of a subset has the $C_w$ on that subset as basis. Indeed
expand $C_w$ for an index in the subset and pass to the quotient.
All remaining coefficients have strictly negative degree.
At a maximal remaining pair, triangularity of the bar with
diagonal one forces the coefficients to vanish. Repeating
proves membership, and triangularity gives equality.

For $s\ge r$, $s>0$, and $r(w)\ge s$ form
\[
 A^{(s)}_w=T_w-\sum_{r(x)<s} v^{-qc}P(w,x)T_x,
                    \qquad q=\ell_0(w)-\ell_0(x),
\]
where the coefficients use cutoff $s$ in Lemma~\ref{lem:quotC}.
These elements form a basis of $I_s^\circ$ by the quotient
description. All correction terms have strictly negative
degree, since $M_s\le M_r$. Use $A^{(0)}_w=T_w$.
Adjoining the unchanged standard vectors outside the ideal
proves the first assertion by the bar argument.

Fix the section at $r$. Use $A_w=A^{(r)}_w$ at support size
$r$, the $A^{(r+1)}_w$ at larger support sizes, and the $T_w$
at smaller ones. This full list is triangular of the required
kind. Modulo $I_{r+1}^\circ$ the $A_w$ give a basis of the
section, and $A_w^*=A_{w^{-1}}$. The classes of $C_w$ therefore
equal $A_w$ up to lower terms of strictly negative degree.
The bar argument works in the section with this basis as well.

In~\eqref{eq:Lcol} after applying $\dagger$ one can replace
$T_{e^{-1}}^\dagger$ by $T_{e^{-1}}$. The change is triangular
for Bruhat order with diagonal signs, since a shorter subword
factors as $j f^{-1}$ with $j\in P$, $f\in\mathcal D_r$,
$f<e$. The space $L^\circ$ is stable under right multiplication
by the Hecke algebra of $P$ since $\pi_r$ commutes with it.
The same argument applies to the finite-entry subspace for a
two-sided ideal. Now group the $B_w$ with support size $r$
by $e$. Each group belongs to the corresponding summand and
thus gives its basis. At $e=1$ the terms with $y=1$ give a
free right $G$-basis of $L^\circ$. Write $B'_w$ for $B_w$ with
$T_y$ replaced by $C_y$. The $B'_w$ realize (1) and (2) as
submodule statements. In (2), $L^\circ J$ for a left ideal $J$
of $G$ is a left submodule since left multiplication acts by
right $G$-linear maps on $L^\circ$.

These spans are bar-stable. For (1) use bar stability of
$L^\circ$ and the residual ideal, and expand $\ol{T_{e^{-1}}}$
as above. For (2) the strict lower terms of this expansion
are already in earlier summands. The term at $e$ has
coefficient one.

We next compare the $B'_w$ with the $A_w$. All standard terms
of $B'_w$ have support size at most $r$, by the calculation
of~\eqref{eq:shrink}. Thus its coefficients on $A_x$ are
exactly its standard coefficients at support size $r$, even
before passing to the section. Every strictly lower term
$A_x$ in this expansion has $d(x)=d(w)$ and coefficient of
degree strictly less than
\begin{equation}\label{eq:columncost}
                    \omega(e(w))-\omega(e(x)).
\end{equation}
For the terms coming only from $C_y-T_y$ this follows by
length additivity with the same $e$. It also covers the
whole assertion for $r=0$.

To prove the estimate for $q>0$, return to the notation of
Lemma~\ref{lem:negC}, with $J$ the retained indices. In a
term still of support size $r$, all first $r$ translations
before $d$ are positive. This proves the assertion on $d(x)$.
The inverse before multiplication by $T_{e^{-1}}$ has
translation signs positive at $J$, negative at $[r]\setminus J$
and zero elsewhere. Indeed $g_J^{-1}$ reflects the coordinates
in $J$, and every other coordinate in the block must now have
nonzero translation. Factor this inverse as $m l v'$ with
$v'$ shortest on the left for $W_0$, $m\in\mathcal D_r$,
$l\in P$. The translation of $v'$ has signed support $\chi_r$,
so $m\chi_r$ is the specified sign vector. In particular
\[
 \omega(m)=qb+
      \sum_{i\notin J,\ i\le r}\big(2(n-r)+r-i\big)a.
\]
For this count the positive entries of $m\mathscr A_0$ in
the first block have larger absolute values than the negative
ones, and the latter are in increasing absolute value. A
negative position $i$ gives exactly one negative root in
each pair with $i<j\le r$, and two for each $j>r$.

Expand $T_eT_m$ and write an output as $T_{e' l'}$,
$e'\in\mathcal D_r$, $l'\in P$. Its coefficient has degree at
most $\omega(e)+\omega(m)-\omega(e')-\omega(l')$ by the
quadratic relation. The further product $T_{l'}T_l$ inside
the parabolic costs at most $\omega(l')$ by multiplying from
the left. The last factor $T_{v'}$ adds length and $e'=e(x)$
since the parabolic fixes $\chi_r$. The first inverse factor
in Lemma~\ref{lem:negC} had cost at most
$\sum_{i\notin J,\ i\le r}(i-1)a$. Adding these bounds and
subtracting $qc$ gives at most
\[
        \omega(e(w))-\omega(e(x))+q(M_r-c).
\]
This proves~\eqref{eq:columncost}.

Finally let $S'$ be the index subset in (1) or (2). Eliminate
all lower terms on $S'$ from each $B'_w$ with $w\in S'$,
retaining its leading $A_w$. The resulting vectors are the
unique basis of the span whose projection to those $A$-coordinates
is the identity. Elimination is finite in each degree bound.
It preserves $d(x)=d(w)$, and the strict bounds
\eqref{eq:columncost} telescope along every chain of
substitutions. In (2) every outside index now has
$\omega(e(x))\ge\omega(e(w))$, so the remaining coefficients
have strictly negative degree. In (1) apply the same elimination
to the two-sided set $U^{-1}$ and use $*$. By uniqueness of
the normalized basis and the finite-entry assertion of
Lemma~\ref{lem:res}, this forces $e(x)=e(w)$ as well.
Again all remaining coefficients have strictly negative
degree. Complete each list by the untouched $A_x$ outside
its subset. The bar argument in the section proves both
claims.
\end{proof}

\roomfor{4}

\subsection{The exact bound for each support ideal}

In the tail of the finite diagram on $r,\ldots,n$ let $h_r$
be the longest element, and put
$\rho_r=s_r\cdots s_{n-1}s_n s_{n-1}\cdots s_r$.
Thus $h_r=\rho_r h_{r+1}$ with $h_{n+1}=1$.
Use $g_0=1$ and set
\[
 x_r=g_{r-1}h_r,\qquad
 w_r=\rho_r g_r h_{r+1}\rho_r
     =x_r(s_{r-1}\cdots s_1s_0)\rho_r .
\]
The parenthesis is $s_0$ if $r=1$. The second expression uses
$g_r=g_{r-1}(s_{r-1}\cdots s_1s_0)$, by the coordinate
description. Both expressions are length-additive
by~\eqref{eq:normalC} and Lemma~\ref{lem:negC}.

\begin{theorem}[A separate boundary for each ideal]\label{th:shell}
For $1\le r\le n$, let $U=\{w:r(w)\ge r\}$. If $a,b\ge0$
and $c>M_r$, then
\begin{equation}\label{eq:shell}
           I_r=\bigoplus_{w\in U} A c_w .
\end{equation}
For $a,b,c>0$ the following conditions are equivalent.
\begin{enumerate}
\item $c>M_r=b+(2n-r-1)a$.
\item The equality~\eqref{eq:shell} holds.
\item $I_r$ is spanned by a subset of the Kazhdan--Lusztig basis.
\item $U$ is a two-sided lower set.
\end{enumerate}
At $c=M_r$ with $a,b>0$ one has
\[
    x_r\sim_R w_rs_r,\qquad
    r(x_r)=r-1,\quad r(w_rs_r)=r.
\]
More precisely the coefficient of $C_{x_r}$ in
$C_{w_rs_r}C_{s_r}$ at equality is $(-1)^{r+1}$.
\end{theorem}

\begin{proof}
The sufficiency statement follows from Lemma~\ref{lem:resKL}
by applying $\dagger$. We work with $C_w$ and $I_r^\circ$ for
the converse.
Clearly (2) gives (3) and (4). To see that (4) gives (2),
restrict the span in the $C$-basis to the finite parabolic on
$0,\ldots,r-1$. Its intersection there has rank $r!$, indexed
by permutations with all $r$ coordinates reflected about $1/2$.
They all have left descent $s_0$. Thus $T_0$ acts by $v_0$
on this ideal. Over the fraction field it lies in the image
of multiplication by $\pi_r$. In fact on the quotient defined
by $T_0=v_0$ each factor $Y_i+v_0^{-1}$ becomes
$v_0D_i+v_0^{-1}$, invertible over that field since it
specializes at parameters one to $2$. This image has dimension
at most $r!$, since $T_0\pi_r=v_0\pi_r$ and $\pi_r$ commutes
with the finite type $A$ part. Hence the ideal contains
$\pi_r$ over the field and then over $A$ by its coordinate
description. The original span contains $I_r^\circ$ by
Lemma~\ref{lem:res}. In each $\mathcal F_j$ the two spaces have
equal rank and $I_r^\circ\cap\mathcal F_j$ is a direct summand,
so equality follows.

For necessity it suffices to work in $\mathcal F_r$.
The ideal has zero intersection with $\mathcal F_{r-1}$
and its intersection with $\mathcal F_r$ has basis the $B_w$
with $\ell_0(w)=r(w)=r$. Such $w$ have $\mu=0$
in~\eqref{eq:normalC}. Use the quotient
\[
  U_r=\mathcal F_r/
      \big((I_r^\circ\cap\mathcal F_r)+\mathcal F_{r-2}\big)
\]
for the left and right actions of $G_n$. It is bar-stable.
Write $[\,\cdot\,]$ for classes. A standard basis is given by
the $T_z$ with $\ell_0(z)=r-1$, together with those with
$\ell_0(z)=r$ and $r(z)<r$. This follows by eliminating the
other terms with the monic $B_w$. The $C_z$ on the first list
form a basis of the image of $\mathcal F_{r-1}$.

Only $q=1$ occurs in the reduction of $[T_w]$ for
$\ell_0(w)=r(w)=r$. We claim that a term of degree $M_r-c$
can occur only if $\ell(w)\ge\ell(w_r)$, with equality in length
only for $w=w_r$. At $w_r$ the entire term of that degree is
\begin{equation}\label{eq:extremalC}
               (-1)^r v^{M_r-c}[T_{x_r}].
\end{equation}
In the last root count of Lemma~\ref{lem:negC}, the sole
unreflected coordinate has absolute value less than $1/2$,
since $\mu=0$. Thus no sum inside the first block can be
negative. The last cost is at most $b+2(n-r)a$. Consequently
the first cost must be $(r-1)a$, so the missing index is $r$. To attain it in $T_\sigma T_{a_J^{-1}w_A}^{-1}$,
one must stay at $\sigma$ at every step of the reduced word
for the inverse factor, using the term $-(u-u^{-1})$.
The word uses every simple reflection of $S_r$, since
$a_J$ is the longest element of $S_{r-1}$. Hence $\sigma$
has no right descent there and $\sigma=1$.

For the remaining product write $d=d_0p$, $e=e_0p'$ with
$d_0,e_0\in\mathcal D_{r-1}$ and $p,p'$ shortest representatives
for $\mathfrak B_{n-r+1}/\mathfrak B_{n-r}$ in the tail. This is the ordinary
parabolic decomposition with respect to $S_{r-1}\times \mathfrak B_{n-r+1}$.
There is no $S_{r-1}$ factor since $d,e$ have no right descents
in $S_r$. The product is
\[
   T_{d_0}T_{g_{r-1}}
      \big(T_p T_y T_{(p')^{-1}}\big)T_{e_0^{-1}} .
\]
Outside the parentheses lengths add for every resulting tail
element, by Lemma~\ref{lem:negC} at $r-1$. The degree of the
parentheses is at most the weight of $p'$. In this quotient
the unique longest representative is $\rho_r$, of weight
$b+2(n-r)a$. To attain that weight we must have $p'=\rho_r$,
and $py$ must have every tail generator as a right descent.
Thus $py=h_r$, so $p=\rho_r$ and $y=h_{r+1}$. This proves the
length assertion, with equality only for $d_0=e_0=1$.
The $r-1$ negative signs and the sign from eliminating $B_w$
give~\eqref{eq:extremalC}.

If $c\le M_r$, the coefficient in~\eqref{eq:extremalC}
survives in $[C_{w_r}]$. Every lower standard term has a
strictly negative coefficient and its reduction has degree
at most $\max(0,M_r-c)$. Thus $C_{w_r}$ does not belong to
$I_r^\circ$. A coordinate span for $I_r^\circ$ would intersect
$\mathcal F_r$ in a coordinate span. No $C_z$ with $r(z)<r$
in this filtered part can belong to that intersection, by the
standard basis description and triangularity in degree $r$.
The required rank would then force inclusion of $C_{w_r}$.
This proves necessity.

Finally take $c=M_r$. Among elements $z\le w_r$ of degree
$\ell_0(z)=r$, all have support size $r$. Indeed obtain a
reduced subword of $\rho_r g_r h_{r+1}\rho_r$ and retain
every $s_0$. Its part from $g_r$ is a reduced word in the
finite left parabolic with $r$ occurrences of $s_0$, hence
reflects all $r$ coordinates about $1/2$ up to permutation.
The other letters are finite and preserve support size.
It follows that for $z\le w_r$ of $\ell_0$-degree $r$ we have
\begin{equation}\label{eq:touch}
     [C_{w_r}]=(-1)^r[C_{x_r}],\qquad
     [C_z]=0\quad(z\ne w_r).
\end{equation}
Indeed subtract the claimed value. What remains is bar-fixed
in the image of $\mathcal F_{r-1}$ and has strictly negative
standard coefficients by~\eqref{eq:extremalC}. It is therefore
zero.

Put $w'=w_rs_r$. This shortens $w_r$ by one. In $C_{w'}C_{s_r}$
the leading term is $C_{w_r}$ and all other indices are below
$w_r$ in Bruhat order. Its image in $U_r$ is zero, since
$[C_{w'}]=0$. Comparing the $[C_{x_r}]$ coefficient by
\eqref{eq:touch} gives $(-1)^{r+1}$. This proves $x_r\le_R w'$.
Conversely $w'$ has reduced prefix $x_r$, hence $w'\le_R x_r$.
Right multiplication by a finite element preserves support
size, which gives the two asserted sizes.
\end{proof}

\begin{corollary}\label{cor:resKL}
Let $a,b\ge0$ and $c>M_r$, with $M_0=M_1$. Each cell meeting
support size $r$ has this support size throughout. The following
data are constant on each such cell of the indicated kind.
\[
\begin{array}{c|l}
\text{two-sided}&r(w),\ \text{two-sided cell of }y(w)\\
\text{left}&\epsilon(w^{-1}),\ \text{left cell of }y(w)\\
\text{right}&\epsilon(w),\ \text{right cell of }y(w).
\end{array}
\]
With the finite input of Section~\ref{sub:finiteinput}, the
two-sided grouping admits an integral affine cellular
refinement on $I_r/I_{r+1}$ by the triples of
Theorem~\ref{th:allC}, choosing the residual datum at the
given weight. The finite labels can in turn be chosen from
any incident finite chamber.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:resKL} to both support ideals and all
the indicated lower sets, and then apply $\dagger$.
A strict decrease in the index $e$ cannot be reversed in
the same support quotient. At fixed $e$ the residual left
lower sets distinguish the left cells of the residual group.
Inversion gives the right assertion. For the affine cellular
refinement use the finite-entry description,
Lemma~\ref{lem:res} and \cite[Theorem~12.6]{ZFinite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Apply Lemmas~\ref{lem:res} and~\ref{lem:resKL}
and Corollary~\ref{cor:resKL}, then Theorem~\ref{th:shell}
at $r=1$. Here $U_1=G_n$ under the quotient $\varphi$ setting
$T_0=-v^{-c}$ and fixing the finite generators. Its kernel
is $I_1^\circ$ by Lemma~\ref{lem:res}. At $c=M_1$,
\eqref{eq:touch} gives $\varphi(C_{w_0s_0\rho_1})=-C_{w_0}$
with $w_0=h_1$.
\end{proof}

\begin{corollary}[Hyperplanes forced by the support ideals]\label{cor:forces}
Every finite arrangement on which the right cell partition
is constant on each facet must contain
\begin{equation}\label{eq:forced}
          c-b=ja,\qquad n-1\le j\le 2n-2 ,
\end{equation}
and the images of these hyperplanes under independent changes
of signs and interchange of $b,c$. The assertion holds also
for the left partition or the two-sided partition alone.
In particular it forces $4n$ distinct hyperplanes in the
full space of signed weights.
\end{corollary}
\begin{proof}
Write $j=2n-r-1$. At every positive point of the stated
hyperplane the two elements of Theorem~\ref{th:shell} lie
in one right cell. Increasing $c$ by any positive amount
separates their two-sided cells, since the support lower
set then contains just one of them. If the hyperplane were
absent, a positive rational point on it avoiding the finitely
many other hyperplanes would lie in an open chamber, a
contradiction. One can clear denominators for integer weights.
Inversion gives the left assertion. Sign transport and diagram
reversal yield four distinct forms up to overall sign for each $j$.
\end{proof}

There is a numerical comparison with the singular parameters of
graded Hecke algebras of type $B$. In the normalization of
\cite[(6), \S6.3]{TangP} one has $d=(b-c)/(2a)$. On
\eqref{eq:forced} this gives $d=-j/2$, among the half-integral
ratios in \cite[Corollary~6.5]{OS}. Here the conclusion concerns
a specified support ideal and a right cell crossing its boundary.

For $n=2$ this recovers the last two families in~\eqref{eq:affwalls}
\cite[Theorem~5.4]{Guilhot}, \cite[Theorem~5.6]{BonSemi}.
Whenever Conjecture~A holds these walls are essential
in the sense of \cite[\S3.D]{BonSemi}.

\begin{example}[Three crossings in rank three]
With $n=3$ and $a=b=1$ we obtain the following table. In the
last column we give the coefficient of $C_{x_r}$ at $c=M_r$.
\[
\begin{array}{ccclc}
\toprule
r&M_r& x_r & w_rs_r & [C_{x_r}]\,(C_{w_rs_r}C_{s_r})\\
\midrule
1&5&h_1&h_1s_0s_1s_2s_3s_2&1\\
2&4&s_0h_2&s_0h_2s_1s_0s_2s_3&-1\\
3&3&s_0s_1s_0h_3&s_0s_1s_0h_3s_2s_1s_0&1\\
\bottomrule
\end{array}
\]
For $c>5$ the quotient by $I_1$ retains exactly the $48$
indices of the finite group on $1,2,3$. At $c=5$ the two
elements in the first row lie in one right cell. The quotient
is still free of rank $48$. The figure shows just the three support walls at $a=1$.
The table gives the nontrivial support ideals spanned by
Kazhdan--Lusztig elements on the dashed line $b=1$.
\begin{center}
\begin{minipage}[c]{.55\linewidth}
\centering
\begin{tikzpicture}[x=1.15cm,y=.436cm,>=Stealth,font=\small]
 \fill[blue!5] (0,2)--(3,5)--(3,6)--(0,3)--cycle;
 \fill[blue!11] (0,3)--(3,6)--(3,7)--(0,4)--cycle;
 \fill[blue!18] (0,4)--(3,7)--(3,7.7)--(0,7.7)--cycle;
 \draw[->] (0,0)--(3.52,0) node[right] {$b$};
 \draw[->] (0,0)--(0,8.15) node[above] {$c$};
 \draw[black!60,dashed] (1,0) node[below,black] {$1$}--(1,7.7);
 \foreach \j/\y in {2/3,3/4,4/5}{
  \draw[blue!50!black,thick] (0,\j)--(3,{3+\j})
                   node[right,black] {$c=b+\j$};
  \draw[black!47,densely dotted] (0,\y) node[left,black] {$\y$}--(1,\y);
  \fill (1,\y) circle (1.65pt);
 }
\end{tikzpicture}
\end{minipage}%
\begin{minipage}[c]{.43\linewidth}
\centering\small
\begin{tabular}{@{}cc@{}}
\toprule
$c$ at $b=1$ & Ideals\\
\midrule
$5<c$       & $I_3,I_2,I_1$\\
$4<c\le5$   & $I_3,I_2$\\
$3<c\le4$   & $I_3$\\
$0<c\le3$   & $\varnothing$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\end{example}

\subsection{Additional hyperplanes from the ends and the finite parabolic}

\begin{theorem}[A lower bound for each partition]\label{th:morewalls}
Let $n\ge2$. Assume the finite type $B$ input of
Section~\ref{sub:finiteinput}. In the full signed weight
space, a finite arrangement on whose facets any one of the
left, right or two-sided partitions is constant must contain
at least $8n+1$ hyperplanes. Besides those of
Corollary~\ref{cor:forces} it must contain
\[
   a=0,\quad b=0,\quad c=0,\quad b=\pm c,\qquad
   b=\pm ja,\quad c=\pm ja\quad(1\le j<n).
\]
\end{theorem}
\begin{proof}
It suffices to exhibit an open part of each proposed
hyperplane where the indicated partition changes on moving
off the hyperplane. We can then take a rational point away
from all other members of the arrangement, as in
Corollary~\ref{cor:forces}.

At weight zero on a simple reflection $s$ one has
$C_s^2=1$, so $1$ and $s$ are both left and right equivalent.
For strictly positive weights the sign map $T_s\mapsto-v^{-X(s)}$
kills every $C_w$ with $w\ne1$, since its value is bar invariant
and has strictly negative exponents. This separates $1$ even
two-sidedly.

For $b=c>0$ and $a>0$ put $I=S\setminus\{s_0\}$,
$J=S\setminus\{s_n\}$, $K=I\cap J$ and let $w_I,w_J,w_K$ be
the respective longest elements. Deleting $s_k$ leaves signed
permutation groups of ranks $k,n-k$. The longest element in
rank $d$ changes all signs, using $d$ end reflections and
$d(d-1)$ adjacent transpositions. The total weight is
\[
 kc+(n-k)b+\bigl(n(n-1)-2k(n-k)\bigr)a.
\]
Both endpoints attain the maximum. The element $z=w_Iw_Kw_J$
has reduced prefix $w_I$ and reduced suffix $w_J$. Indeed
$w_Iw_K$ has no right descent in $K$ or outside $I$, hence none
in $J$, and the other assertion follows by symmetry. By
\cite[Example~3.11 and Theorem~5.4]{BGasym}, using the empty
tail at $I$ and taking inverses, $z\sim_R w_I$.
For $c>b$ only $w_J$ attains the maximum, so $z$ is still in
the lowest two-sided cell and $w_I$ is not. Inversion gives the
left assertion.

Finally take $a,b>0$ and $c>b+2(n-1)a$. By
Theorem~\ref{th:shell} the complement of $W_I$ is a two-sided
lower set. A path leaving $W_I$ cannot return, and multiplication
inside the parabolic has the same Kazhdan--Lusztig coefficients.
A generator outside $I$ acting on a parabolic basis element
gives only terms outside $W_I$, by the support ideal.
Thus the restrictions of all three partitions are exactly
the corresponding finite ones.

For each $1\le j<n$, take $b=ja$ in this open region.
On moving $b$ slightly in either direction, the number of
cells of each kind in this restriction increases strictly,
by \cite[Corollary~13.6]{ZFinite}. Thus each plane $b=ja$
is forced. Independent sign changes and reversal give the
remaining images, including $b=-c$. The families are distinct
as hyperplanes up to an overall sign, giving
$4n+3+2+4(n-1)=8n+1$.
\end{proof}

\begin{example}[Separating the sources of the walls]\label{ex:wallcount}
For the first three ranks, the count is
\[
\begin{array}{c|rrrr|r}
 n&\text{support}&\text{zero weights}&\text{equal ends}
       &\text{finite parabolic}&\text{total}\\ \hline
 2& 8&3&2&4&17\\
 3&12&3&2&8&25\\
 4&16&3&2&12&33
\end{array}
\]
For $n=2$ this exhausts~\eqref{eq:affwalls} together with
the three coordinate hyperplanes. At $n=3$, fix $a=2,c=14$.
For $b=1,2,3,4,5$ the quotient at support zero is in the
strict region throughout. On its finite indices the numbers
of left cells are $20,14,20,16,20$ and the numbers of
two-sided cells are $10,6,10,7,10$,
by \cite[Example~13.7]{ZFinite}. For $n\ge3$ the table gives
lower bounds. We do not need the existence of a controlling
finite arrangement in these ranks.
\end{example}

\section{Transfer in affine rank two and infinite dihedral type}\label{sec:aff}

\subsection{Coordinate transfer with finite cell partitions}
We use the hypotheses of Definition~\ref{prop:P} at both
weights of a weak specialization. In particular the set of
values of $\ba$ is finite and every $e_\cc$ is a finite sum.
The criteria in \cite[Theorem~3.4]{Cui} and
\cite[Theorem~2.7]{CuiY} construct affine cellular chains
from asymptotic data of a basis. We also need to compare two
bases at different weights.

In the algebra at $X$ let $M=\bigoplus_w\Z c_w^X$. For
$E\subseteq W$ write $M[E]$ for the coordinate submodule
and $p_E$ for the projection onto it, also after extension
to $A=\Z[\Gamma_X]$. On $M[\cc]=J_\cc$ write juxtaposition
for leading multiplication, $\star$ for the Hecke product on
$V_\cc$ after extension and dots for the external actions.
For a two-sided lower set $I$ at $Y$ put
\[
       B_I=\bigoplus_{w\in I}\Z b_w,\qquad
       F_I(E)=A\otimes_\Z p_E B_I ,
\]
where $b_w$ is given by~\eqref{eq:atrans}. Use $E=\cc$ or
a left or right cell at $X$.

\begin{proposition}[Transfer for infinite groups]\label{prop:inftransfer}
Suppose $Y\to X$ is a weak specialization and both weights
satisfy the conditions of Definition~\ref{prop:P}. On a cell
section at either weight, with $e=e_\cc$, one has
\begin{align}
 h\cdot x&=(h\cdot e)x,& x\cdot h&=x(e\cdot h),\label{eq:ext}\\
 x\star y&=x\Phi_\cc y,& \Phi_\cc&=e\star e=\Phi_\cc^* .
 \label{eq:sandwich}
\end{align}
For $Y\to X$ one has
\begin{equation}\label{eq:pivot}
   p_E B_I=B_I\cap M[E]
       =\bigoplus_{w\in I\cap E}\Z\,p_E b_w .
\end{equation}
Assume that the three partitions at $Y$ refine those at $X$.
Take initial segments $I'\subset I$ of a linear extension
of the two-sided order at $Y$, with difference a cell $\dd$
contained in $\cc$. For a left cell $D\subseteq\cc$ at $X$
there are isomorphisms induced by projection
\begin{align}
 \spc V_\dd^Y &\simeq F_I(\cc)/F_{I'}(\cc),\label{eq:algtransfer}\\
 \bigoplus_{\substack{D'\text{ left at }Y\\D'\subseteq\dd\cap D}}
       \spc V_{D'}^Y &\simeq F_I(D)/F_{I'}(D).\label{eq:lefttransfer}
\end{align}
The first respects both actions, multiplication and $*$.
The second is left linear, and inversion gives the right version.
If every fine ring $J_\dd$ is a matrix ring over a
commutative affine $\Z$-algebra $B_0$ free as a $\Z$-module,
with transpose as involution, the
resulting chain refines the two-sided cells at $X$ by affine
cell ideals with coefficients $A\otimes_\Z B_0$.
\end{proposition}
\begin{proof}
We give the local finiteness details of
\cite[Theorem~3.2, Proposition~3.5, Lemma~4.1 and
Theorem~4.2]{ZFinite}. In (4) of Definition~\ref{prop:P}
take the leading coefficient in the variable on the right.
The left action then commutes with ordinary right multiplication
by $J_\cc$. Evaluating at its unit and arguing on the other
side gives~\eqref{eq:ext}. Consequently
$x\star y=(x\star e)y=x(e\star e)y$, giving~\eqref{eq:sandwich}.
This needs no inverse of $\Phi_\cc$.

Since $A\otimes B_I$ is an ideal and the $b_w$ are constant,
$B_I$ is invariant under all coefficient operators
$[v^g](c_x\,\cdot\,)$ and $[v^g](\,\cdot\,c_x)$.
For $d$ a value of $\ba$ let $q_d$ project onto that value.
For $u=\sum_{\ba(x)=d}u_xt_x$ of finite support form the
corresponding combination $L$ of the left operators at $g=d$.
The degree bound gives $q_bL=0$ for $b<d$ and the leading
support rule gives $q_d L(m)=u q_d(m)$. Descending on the
finite list of values, $(1-\sum_{b>d}q_b)L$ acts on $B_I$.
Taking for $u$ first the sum of the units at $d$, then a
single cell unit, then $e_D$, gives $q_d,p_\cc,p_{D^{-1}}$.
Right operators give $p_D$. Thus the image in~\eqref{eq:pivot}
is the intersection.

The coordinate restriction $p_I\colon B_I\to M[I]$ is an
isomorphism by~\eqref{eq:atrans}. Its triangular inverse has
finite columns since lower Bruhat intervals are finite.
The two coordinate projections commute, so $p_I$ identifies
$p_E B_I$ with $M[I\cap E]$, with the indicated unitriangular
basis. The same argument for $I'$ gives a nested basis.

The quotient $A\otimes(B_I/B_{I'})$ is the specialized fine
section. Projecting to $\cc$ changes a representative only by
a vector in the previous step, since every other cell has an
empty difference of indices in~\eqref{eq:pivot}. Thus projection
preserves products, actions and inversion. This proves
\eqref{eq:algtransfer}. Different left cells in a two-sided
cell are incomparable on the left, so both column decompositions
are left-module decompositions. On the sum of the fine columns
inside $D$, projection to $D$ maps the basis to the basis in
\eqref{eq:pivot} with the same indices. This proves
\eqref{eq:lefttransfer}.

In fine matrix coordinates the left action is multiplication by
$h\cdot e_\dd$ and the right action is multiplication by the
transpose for $h^*$. This realizes~\eqref{eq:affdef} with
one column, and the formulas specialize. Order first the
two-sided cells at $X$, then the fine sections in each of
them. The vectors $p_\cc b_w$ on the new indices give a
complement stable under inversion. These representatives also
lift into the full algebra. All inclusions split over the
coefficient ring, so the formulas persist after base change.
\end{proof}

We next justify the use of lexicographic parameters in the
rank-two tables. A finite list of comparisons for the whole basis
cannot be assumed at the outset.

\roomfor{7}
\begin{lemma}[Finite tests for the cells]\label{lem:afft}
For $\widetilde C_2$ and $\widetilde G_2$, the assertions of
Section~\ref{sub:aff} on partitions, leading coefficients, cell
units and independent actions extend to positive weights in every
totally ordered abelian group. Within a chamber the
listed two-sided order is a common order containing all actual
two-sided comparisons. On each open chamber the based leading
ring is constant on the pieces of a finite rational subdivision.
\end{lemma}

\begin{proof}
Take the subgroup generated by the weights. It is finitely generated
and torsion-free. Choose homomorphisms to $\Z$ which eventually
preserve the sign of each fixed nonzero element. To do so, enumerate
these elements and apply the finite sign assertion of
\cite[Lemma~2.2]{ZS} to successive initial segments. Start with
the forms defining the facet. The resulting integer weights lie
in that facet. Equalities in the subgroup are preserved throughout.

On a fixed finite union of lower Bruhat intervals, the bar
recursion uses finitely many comparisons. Consequently every
specified finite list of products and every tensor identity on
specified indices is obtained, for sufficiently late terms, by
evaluating the corresponding formulas over the original ordered
group. Distinct exponents in this finite calculation remain
distinct. This applies also to comparison with the degree form
assigned by the tables to the output cell. In particular the
table degree bounds hold and all prescribed distinguished elements
have their prescribed degrees, by the coefficient in their squares.
For each element $x$ in a listed left cell $D$ with listed
distinguished element $d$, the leading terms in
\[
                    c_x c_d,\qquad c_{x^{-1}} c_x
\]
at $x$ and $d$, respectively, have the prescribed nonzero signs
by P2, P5, P7 and P13. Here the first sign is the sign of $d$,
also determined by its square. Thus every listed degree is attained
and $x\sim_L d$. No extraneous preorder comparison is possible,
since a finite path would persist at the integer weights. Inversion
and generation of two-sided equivalence by left and right equivalence
give the other two partitions. For the latter assertion, along a
two-sided path within one listed cell each step stays in a listed
left or right cell by P9 or P10 for the integer weights.
This argument gives containment of the actual order in the
listed order, which is all that we need.

The independent-variable identities, support and unit formulas
pass term by term, as do the strict degree comparisons for comparable
cells. On an open chamber, the matrix descriptions in
Section~\ref{sub:aff} for the infinite cells have fixed indices
and signs. For any pair of basis elements the product in those
coordinates is independent of the parameter in the chamber.
The finite test for each coefficient therefore gives that same
product at the ordered-group weight. For the finite cells only
finitely many products remain. Collecting the comparisons for
these products yields the asserted finite subdivision of the
open chamber.
\end{proof}

\begin{lemma}\label{lem:openaff}
On an open chamber the integral leading rings with involution
are the matrix rings of Table~\ref{tab:generic} with transpose.
The augmented integral two-sided and left and right cell modules
are isomorphic at any two weights in that chamber, using the
same cells as subsets of $W$. For two-sided cells the isomorphisms
preserve multiplication and involution.
\end{lemma}
\begin{proof}
We first detail the $\Gamma_3$ row of Table~\ref{tab:generic}
when $0<a<b$ in type $\widetilde G_2$. We use the numbering
of \cite[Fig.~2 and Proposition~5.3]{GPG}. Put $X=q^a$,
$Y=q^{b-a}$ and $B=\Z[\epsilon]/(\epsilon^2-1)$. In the
two three-dimensional matrices of that proposition retain
$\epsilon$ as an indeterminate subject to $\epsilon^2=1$.
The resulting matrices are
\[
 \rho(T_0)=\begin{pmatrix}
  -(XY)^{-1}&0&0\\1&XY&0\\0&0&-(XY)^{-1}
 \end{pmatrix},\qquad
 \rho(T_1)=\begin{pmatrix}
 -X^{-1}&0&0\\0&-X^{-1}&0\\1&0&X
 \end{pmatrix},
\]
\[
 \rho(T_2)=\begin{pmatrix}
 XY&1&\epsilon+Y+Y^{-1}\\0&-(XY)^{-1}&0\\0&0&-(XY)^{-1}
 \end{pmatrix}.
\]
The two evaluations at $\epsilon=1,-1$ together are injective
on $B$, so the defining relations and the vanishing on cells
strictly below $\Gamma_3$ follow from those two representations.

For a word in position $(i,j)$ in the following arrays, the
coefficient of $XY$ in $\rho(T_w)$ is $E_{ij}$ in the first
array and $\epsilon E_{ij}$ in the second.
\[
 \begin{pmatrix}
  2&20&21\\02&0&021\\12&120&121
 \end{pmatrix},\qquad
 \begin{pmatrix}
  212&2120&2121\\0212&02120&02121\\1212&12120&12121
 \end{pmatrix}.
\]
Here and in the following calculation $X,Y$ are treated as
independent before evaluation. To verify the arrays, the
$(1,1)$ entry for $212$ is $X+\epsilon XY$. Multiply the
matrices for $2$ and $212$ on either side by $1,\rho(T_0)$
or $\rho(T_1)$ as indicated, using the single letter $0$
in position $(2,2)$ of the first array. In each entry the
exponents of $X$ and $Y$ are separately at most one. The
same bounds for the remaining reduced subwords follow by
multiplying the matrices for
\[
 \varnothing,\ 01,\ 012,\ 0120,\ 0121,\ 020,\ 0210,\
 1,\ 10,\ 1210,\ 210 .
\]
Consequently only $XY$ can have degree $b$, and the passage
from $T_w$ to $C_w$ preserves this coefficient. The arrays
give the eighteen elements of $\Gamma_3$ in
\cite[Fig.~2]{GPG}. The only cells strictly above it are
represented by the identity and $s_1$, of degrees less than
$b$. In a product of two $C$-elements from $\Gamma_3$ the
other terms belong to lower cells, which act by zero.
Comparing degree $2b$ thus identifies the leading product
with multiplication in $\Mat_3(B)$. Word reversal acts by
transpose. This proves the required integral identification
without splitting the two signs over $\Z$.

For the involution in general, consider a signed matrix basis in the table.
An idempotent which is a signed basis vector must be $E_{ii}$.
For the two-dimensional coefficient ring this follows by squaring
$u$, and the polynomial rings are domains. The cell unit is the
matrix identity. Consequently the distinguished idempotents give
all the $E_{ii}$. The trace is the sum of the coefficients of
the trivial basis element on the diagonal. Since the coefficient
bases are self-dual, transpose is the unique map dualizing the
signed matrix basis under this trace. Definition~\ref{prop:P}(3)
identifies that map with $*$.

For the second assertion, in addition to the leading product
record only the finitely many products $c_s c_d$ with $s\in S$
and $d$ distinguished, and the signs of the $d$. By the proof
of Lemma~\ref{lem:afft} this requires only a finite refinement of
the subdivision. Now \eqref{eq:ext} determines the action of each
generator on \emph{every} column from these products. Thus the
augmented actions are fixed on each piece. The multiplication in
the quotient is determined by these actions and the augmented
elements of the algebra acting on it. More directly,
$\Phi_\cc=e_\cc\star e_\cc$ is given by finitely many products
$c_d c_{d'}$, which we can include in the same subdivision.

Replace the two weights by integer points in their respective
pieces and join the points by a segment. On approaching a break
point from one side use the lexicographic weight given by the
point and the direction into that side. Its finite tests agree
with those on the adjacent open segment. The partitions coincide
at all three weights, including the break point. Hence
\eqref{eq:algtransfer} and~\eqref{eq:lefttransfer} in
Proposition~\ref{prop:inftransfer} identify the augmented
sections across the break point. Composing along the segment
proves the claim. This argument requires no uniform bound on
the support of the full transition matrix.
\end{proof}

\roomfor{9}
\subsection{All incident chambers in two affine families}

\begin{theorem}\label{th:aff}
Let $W$ be of type $\widetilde C_2$ or $\widetilde G_2$. For
every weight $X$ and every incident chamber of~\eqref{eq:affwalls}
there is an integral affine cellular filtration refining the
two-sided cells of $X$. Within these cells its sections are
indexed by the two-sided cells of the chosen chamber and have
the coefficient rings in Table~\ref{tab:generic}, extended to the
wall parameter ring. The complements have constant bases in
the wall coordinates. The filtration specializes to any coefficient
field. Bonnaf\'e's Conjecture~B holds for these groups, for all
three kinds of cells.
\end{theorem}

\begin{proof}
First suppose $X$ is positive. Take any weight $Y$ in the given
chamber and form $Y^\flat=(X,Y)$ as before. The three partitions
refine by the incidence theorem of Section~\ref{sub:aff} and
Lemma~\ref{lem:afft}. Proposition~\ref{prop:inftransfer} and
Lemma~\ref{lem:openaff} give the claimed affine cell sections.
Their bases are the signed matrix bases in Table~\ref{tab:generic}
transported by \eqref{eq:pivot}. For the augmented assertion use
a linear extension of the common chamber order in
Lemma~\ref{lem:afft}. It respects the actual orders at $Y^\flat$
and $Y$. Apply \eqref{eq:algtransfer} and~\eqref{eq:lefttransfer}
at $Y^\flat$ and then the augmented comparison of
Lemma~\ref{lem:openaff}. The column grouping respects one-sided
comparisons as in the proof of \cite[Corollary~4.4]{ZFinite}.

We give the details on coordinate hyperplanes. At a nonzero
nonnegative weight, the zero parabolic $G$ is finite. For
$\widetilde G_2$ the positive subgroup of~\eqref{eq:cross} is
$\widetilde A_2$ with equal weights in both cases. If the single
node has weight zero, the middle node and its conjugate have
product of order three and each joins the remaining node by an
edge labelled three. If the two conjugate nodes have weight zero,
the other node has three conjugates under their parabolic, again
with pairwise products of order three.

For $\widetilde C_2$ write $p,r,q$ along the diagram. The table
lists the positive simple reflections, up to interchanging $p,q$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Zero nodes & Positive simple reflections & Type\\
\midrule
$p$ & $r,\,q,\,prp$ & $\widetilde C_2$\\
$r$ & $p,\,rqr\,;\ q,\,rpr$ & $\widetilde A_1\times\widetilde A_1$\\
$p,q$ & $r,\,pqrqp\,;\ prp,\,qrq$ & $\widetilde A_1\times\widetilde A_1$\\
$p,r$ & $q,\,rprqrpr\,;\ rqr,\,prqrp$ & $\widetilde A_1\times\widetilde A_1$\\
\bottomrule
\end{tabular}
\end{center}
In the last three rows the two pairs are parallel pairs of
reflecting lines. For instance use $p$ in $x=0$, $q$ in $y=1$
and $r$ in $x=y$. Reflection of these lines gives every row.
The positive groups therefore have the required properties by
Lemma~\ref{lem:afft} or the split and dihedral inputs of
Section~\ref{sub:aff}. For the unequal infinite dihedral group
the formulas in \cite[\S17]{LusztigBook} use only the order of
the two positive weights and carry over by the same finite tests.
The crossed product argument of Section~\ref{sub:asym} applies.
All partitions here are those for integer points of the same
facet, by this description and the positive case. Hence the
incidence assertion also extends to these faces. At $X=0$ there
is one cell of each kind, $J$ is the group ring in signed
coordinates and the only degree is zero. The same proof now
works at all nonnegative weights. Sign transport finishes the
proof. All scalar extensions used on the sections are split on
the underlying modules.
\end{proof}

\begin{example}[The intersection in type $\widetilde C_2$]
At $a=b=c>0$ eight open regions meet in the notation of
\cite[\S3.2]{GPC}. In the $(a,b,c)$ coordinates take the perturbation
$(1,1+2\epsilon,1-\epsilon)$ with a positive
infinitesimal $\epsilon$. Its lowest layer has an $8$ by $8$
matrix basis over $\Z[\Gamma][z_1,z_2]$. On the wall the layer
is still given by this tensor presentation, through the projections
$p_\cc b_w$. In particular no replacement of the translation
lattice by the extended lattice on the line $b=c$ is necessary.
For the chamber on the reflected side, interchange the end nodes.
\roomfor{14}
On the slice $a=1$, only the four indicated lines
of~\eqref{eq:affwalls} pass through the equal-weight point.
\begin{center}
\begin{tikzpicture}[x=1.05cm,y=1.05cm,>=Stealth,font=\small]
 \fill[blue!9] (0,0)--(1.90,0)--(1.90,-1.90)--cycle;
 \draw[black!62,thick] (-1.90,-1.90)--(1.90,1.90)
 node[right] {$b=c$};
 \draw[black!62,thick] (-1.90,1.90)--(1.90,-1.90)
 node[right] {$b+c=2a$};
 \draw[black!62,thick] (0,-1.95)--(0,1.95)
 node[above] {$b=a$};
 \draw[black!62,thick] (-1.95,0)--(1.95,0)
 node[right] {$c=a$};
 \fill (0,0) circle (1.35pt);
 \node at (-.62,.25) {$X$};
 \draw[blue!75!black,-{Stealth[length=6pt]},very thick]
 (0,0)--(1.62,-.81)
 node[right,blue!65!black] {$(2,-1)$};
\end{tikzpicture}
\end{center}
The horizontal and vertical displacements are $b-a$ and $c-a$,
respectively. The arrow is the perturbation direction.
\end{example}

\begin{example}[A finite section with two internal labels]
In $\widetilde G_2$ at $a=b$, perturb $a$ upwards. The chamber
cell $\Gamma_3$ contributes a section of rank $3^2\cdot2=18$.
In that section the ideal of the coefficient ring spanned by
$1+u$ gives a further rank-nine step, with $u$ acting as $1$.
The quotient has $u=-1$. The two steps remain free in
characteristic two, where the coefficient ring is the ring of
dual numbers. Splitting the two rational central idempotents
would have required division by two.
\end{example}

\subsection{Infinite dihedral walls}
Let $W$ be infinite dihedral. The following calculation also
specifies the product at the intersection of the two axes.

\roomfor{4}
\begin{proposition}\label{prop:infdi}
There is an integral affine cellular filtration on every infinite
dihedral wall and from either incident side. For a perturbation
with $s$ heavier than $t$, the successive coefficient algebras
are $A[z],A,A$ with column sizes $2,1,1$, respectively, where
$A=\Z[\Gamma]$.
\end{proposition}
\begin{proof}
After sign transport take the chamber $b=X(s)>a=X(t)>0$.
The lowest cell consists of all words containing $s$, and
the other cells are $\{t\}$ and $\{1\}$. We use the
infinite version of the calculation in
\cite[proof of Proposition~9.1]{ZFinite}. Put
\[
 k_s=v^b+v^{-b},\qquad k_t=v^a+v^{-a},\qquad
 \zeta=v^{b-a}+v^{a-b},\qquad P_h=c_{s(ts)^h}.
\]
Set $P_{-1}=0$. The generator formulas of
\cite[\S17]{LusztigBook} give, for $h\ge0$,
\begin{equation}\label{eq:cheb}
 c_sc_tP_h=P_{h+1}+\zeta P_h+P_{h-1},\qquad c_sP_h=k_sP_h .
\end{equation}
There is no terminal relation. With the polynomials $S_h$
of Section~\ref{sub:ranktwo}, identify $S_h(z)E_{ij}$ with
$c_t^iP_hc_t^j$ for $0\le i,j\le1$. These words are exactly
the basis elements of the lowest ideal, with $*$ transposing
the indices. Since $S_h$ is monic of degree $h$, they give
$\Mat_2(A[z])$ as an $A$-module. Left multiplication by
$c_s,c_t$ has respective matrices
\[
   \begin{pmatrix}k_s&z+\zeta\\0&0\end{pmatrix},\qquad
   \begin{pmatrix}0&0\\1&k_t\end{pmatrix}.
\]
Using $P_h=S_h(c_sc_t-\zeta)P_0$ and $c_t^2=k_tc_t$ gives
$X\star Y=X\Psi Y$ with
\begin{equation}\label{eq:psi}
           \Psi=\begin{pmatrix}
                    k_s&z+\zeta\\z+\zeta&k_t(z+\zeta)
                 \end{pmatrix}.
\end{equation}
Thus the ideal $\HH_X c_s\HH_X$ has a free column of rank
two over $A[z]$. The other two sections have rank one over
$A$. This proves the assertion in the open chamber.

For $b=a>0$, $b>a=0$, or $b=a=0$, start with the indicated
strict inequalities lexicographically and specialize.
The two-sided and one-sided refinements follow from
\cite[Proposition~5.2]{BonSemi} and the dihedral partitions of
\cite[\S8]{LusztigBook} and~\eqref{eq:cross}. The coordinate
proof in Proposition~\ref{prop:inftransfer} transfers the
displayed presentations. At equality $b=a>0$ the first two
sections lie in the nonidentity wall cell. At $b>a=0$ the last
two lie in the top wall cell $\{1,t\}$. At the origin the first
ideal is generated by $1-T_s$ and all three sections are in
one wall cell. The lifts are constant and stable under inversion.
\end{proof}

\begin{example}
At the origin \eqref{eq:psi} specializes to
$\left(\begin{smallmatrix}2&z+2\\z+2&2(z+2)\end{smallmatrix}\right)$
with determinant $4-z^2$. In characteristic two its diagonal
vanishes. The column presentation survives even where this form
degenerates.
\end{example}

The construction is compatible with finite direct products.
For two affine cell sections the tensor of their columns has
coefficient algebra $B_1\otimes_k B_2$ and the tensor of their
forms gives its product. Tensor the split complements in a
linear extension of the product order. This includes products
with finite factors having cellular data over the same ring.

\section{The middle hyperplane and residual cell modules}\label{sec:middle}

At zero middle weight, a tensor product of rank-one algebras
replaces the lift through the finite parabolic. We first
construct a chain for the whole hyperplane. We then compare
its cells with the support levels in Section~\ref{sec:sharp}.

\subsection{Permuting the tensor factors}

For an algebra $D$ over $A$ put
$D\wr S_n=D^{\otimes n}\rtimes S_n$, with $g$ permuting tensor
positions, and use the involution induced by the given involution
and $g^*=g^{-1}$. This is the wreath product. We give the version
of the cellular wreath construction \cite{Geetha,WrGreen} needed
for a polynomial coefficient algebra.

\begin{proposition}\label{prop:wr}
Suppose $D$ has a finite affine cellular chain over $A$ with
coefficient rings $A$ or $A[z]$, trivial coefficient involutions,
and free columns. Suppose its split complements have bases
lifting the tensor coordinates with exact flip. Then
$D\wr S_n$ has an affine cellular chain refining the orbits of
tensor products of the sections of $D$.
\end{proposition}
\begin{proof}
Use a chain indexed by $1,\ldots,l$, and write $B_i,d_i$ for
the coefficient ring and column rank of section $i$.
A word of length $n$ in the section indices describes a tensor
product of complements. Order the orbits of words by the
componentwise order on their increasingly sorted representatives,
and extend linearly. An initial span, with arbitrary group
elements appended, is an ideal since multiplication in a factor
can only decrease the index and permutations preserve its orbit.

For a sorted representative $\alpha$ with counts $k_i$ put
\[
 G_\alpha=\prod_i S_{k_i},\qquad
 C_\alpha=\bigotimes_i (B_i^{\otimes k_i}\rtimes S_{k_i}),
 \qquad
 m_\alpha=\frac{n!}{\prod_i k_i!}\prod_i d_i^{k_i}.
\]
The orbit section is a matrix space of size $m_\alpha$ over
$C_\alpha$. Here are coordinates including the involution.
For every word $\beta$ of the orbit fix $p_\beta\alpha=\beta$.
Write $[u,b,v]$ for tensor coordinates in word $\alpha$, with
$u,v$ tuples of basis indices and $b\in\bigotimes_i B_i^{\otimes k_i}$.
A matrix entry in row $(\beta,u)$ and column $(\gamma,v)$
with value $b g$, $g\in G_\alpha$, stands for
\begin{equation}\label{eq:wrcoord}
 p_\beta[\,u,b,gv\,]\,g p_\gamma^{-1}
 \quad\text{in the crossed product}.
\end{equation}
Indeed the group component takes $\gamma$ to $\beta$, and it
uniquely determines $g$ given these words. Applying $*$ gives the
opposite entry with value $g^{-1}b$. Left multiplication by a
factor of $D^{\otimes n}$ acts in the row after conjugation by
$p_\beta$ and is independent of the column. A permutation $h$
takes the row word to $h\beta$, and
$p_{h\beta}^{-1}hp_\beta\in G_\alpha$ permutes the row indices
and left multiplies the entry. Thus left actions are matrices
over $C_\alpha$ and right actions are their adjoints. In
particular any two-sided ideal of $C_\alpha$ gives an invariant
matrix subspace.

If $B_i=A[z]$, the corresponding factor of $C_\alpha$ is the
specialization at $u=1$ of $\mathcal P_{k_i}$, extended to $A$. If $B_i=A$, it is the
symmetric group ring and we use the type $A$ cellular basis
at parameter one \cite{DJMathas,MathasUnits}. Take the tensor product cellular chain of these
coefficient algebras, as at the end of Section~\ref{sec:aff}.
In each section replace its column $\Delta$ by $m_\alpha$ copies
of $\Delta$. The matrix actions just calculated give exactly
the required bimodule presentation. Formula~\eqref{eq:wrcoord}
on the chosen complements lifts these coordinates with exact
involution. This proves the assertion.
\end{proof}

\begin{theorem}[The middle weight zero]\label{th:mid}
In type $\widetilde C_n$, $n\ge2$, let the weights in diagram
order be $c,a,\ldots,a,b$. On the entire hyperplane $a=0$ there
is an integral affine cellular filtration refining the two-sided
cells. The arrangement on this hyperplane is
\[
                  b=0,\qquad c=0,\qquad b=c,\qquad b=-c .
\]
For any incident chamber \emph{within this hyperplane}, the chain
can be chosen to refine the corresponding orbit sections.
All these chains admit arbitrary coefficient specialization.
\end{theorem}
\begin{proof}
The middle generators give $S_n$. The subgroup generated by
the conjugates of the two ends under $S_n$ is a product of
$n$ infinite dihedral groups. Indeed in the usual signed
permutation realization with translations by $\Z^n$, the end
reflections act in one coordinate as $x\mapsto -x$ and
$x\mapsto1-x$, respectively. Conjugating produces both
reflections in every coordinate, with different coordinates
commuting. We have
\[
    \HH_X\simeq \HH_{\rm dih}(c,b)\wr S_n
\]
by \cite[Proposition~2.10]{BonSemi}, using only the middle
nodes for the zero-weight parabolic. Its hypothesis allows one
or both remaining weights to be zero. The involution on the
right is the one in Proposition~\ref{prop:wr}. Replacing the
group basis by its sign twist accommodates the dagger convention.

By \cite[Corollaries~2.12--2.13 and Proposition~5.2]{BonSemi},
the two-sided cells are the permutation orbits of tuples of
dihedral cells with the group factor appended. The left cells
come from tuples of left cells by left translation by $S_n$,
and the right cells by inversion. In particular the displayed
arrangement controls all three partitions. To see that all four
lines are needed, on either zero axis the identity merges
with the corresponding reflection. On the positive diagonal
the two reflections are in the same two-sided dihedral cell,
and on either side they are separated. Keeping all other
coordinates equal to the identity detects the change even
after taking permutation orbits. Sign transport gives the
other diagonal. The orbit order on
two-sided cells is the order induced by componentwise comparison.

Choose the indicated side in Proposition~\ref{prop:infdi}.
It gives an ordered list of three sections, with contiguous
groups belonging to individual wall cells. In the orbit ordering
of Proposition~\ref{prop:wr} first order the coarser wall orbits
and then order the fine orbits over each one. This is allowed
because replacing a letter by an earlier letter can only
decrease its wall cell or leave it unchanged. The chosen
dihedral complements lift in those wall coordinates. The remaining
steps are exactly the chains of $C_\alpha$ in the proposition.
The splittings and the bimodule identities persist under base change.
\end{proof}

\begin{example}[A section in rank three]\label{ex:C3}
Let $a=0$ and $b=c>0$. Approach from $b>c$ in this plane.
The orbit using the polynomial section twice and the top section
once has $m_\alpha=3\cdot2^2=12$. The two steps of
Example~\ref{ex:poly} give columns of ranks $24,12$ over
$A[t_1+t_2,t_1t_2]$ and $A[t_1]$, respectively.
Both lie over the wall orbit with two nonidentity dihedral cells
and one identity cell. The same ranks occur at the origin,
now in the single two-sided cell.
\end{example}

\roomfor{8}
\subsection{Specialization to the middle wall}

\begin{theorem}[Comparison with the zero middle weight]\label{th:end}
Let $X=(c,0,b)$ with $c>b\ge0$, using the order left, middle,
right. The two-sided cells of $X$ are given exactly by the
two-sided line of Corollary~\ref{cor:resKL}, and likewise for
left and right cells using their respective lines. In particular
if $b=0$ they are given by support size, inverse signed support
and signed support, respectively.

Let $Y=(c_Y,a_Y,b_Y)$ satisfy $a_Y,b_Y\ge0$ and
$c_Y>b_Y+2(n-1)a_Y$. If the finite residual partitions
at $Y$ refine those at $X$ in every rank up to $n$, all
three partitions at $Y$ refine those at $X$. This applies
in particular to any nonnegative infinitesimal perturbation
of $X$ and, when $b=0$, to the entire nonnegative region
defined by~\eqref{eq:boundC}.
For weak specialization from such a $Y$ to $X$, the support
ideals and their affine cellular chains specialize to $X$.
At $X$ the residual bases can be chosen so that the chain
refines the actual wall cells.
\end{theorem}
\begin{proof}
In the dihedral factors of Theorem~\ref{th:mid} let $p$ be the
reflection about $1/2$ and $q$ the reflection about zero.
For $c>b>0$ the words containing $p$ form the bottom cell.
They are precisely the transformations with nonzero translation.
The two left cells there consist of words ending in $p$ and
in $q$, distinguished by the sign of the translation of the
inverse. The other two cells are $\{q\},\{1\}$. For $b=0$
the two left cells with nonzero translation are still
distinguished in this way, by the zero-weight construction
with the two reflections about $1/2$ and $-1/2$. Now
$\{q,1\}$ is a single cell.

Appending the permutations, the two-sided orbits therefore
record $r$ and, for $b>0$, the number of sign changes on the
remaining coordinates. The left cells record the signed support
of the inverse and, for $b>0$, which of its other coordinates
carry a sign change. In~\eqref{eq:normalC} the shortest
representatives $d,e$ send the last $n-r$ coordinates in
increasing order and without signs to the respective
complements. Thus the extra data are exactly the two-sided
and left cells of $y$ in the finite signed permutation group
with middle weight zero. This last assertion also follows
directly from~\eqref{eq:cross} for the permutation subgroup
acting on the product of rank-one factors. Inversion handles
the right cells. The refinement now follows from
Corollary~\ref{cor:resKL}. For nonnegative infinitesimal
perturbations, finite incidence applies by
Section~\ref{sub:finiteinput}. In fact if $b>0$, the finite
perturbation with positive middle weight is asymptotic in
every required rank. If $b=0$ the residual partition is
indiscrete. Specialization of the ideals
uses their generators $p_r$ and that of the chains uses
Theorem~\ref{th:allC}. The last assertion follows by choosing
the finite datum at $X$ in Lemma~\ref{lem:res}.
\end{proof}

The other end gives the corresponding statements after reversing
the diagram. The support filtration generally groups several
two-sided cells. Theorem~\ref{th:end} identifies the precise
groups at the indicated zero middle weight. It does not require
a classification of the individual cells throughout the open
region.

\begin{corollary}[Signed comparison of the partitions]\label{cor:signed}
Fix $X=(c,0,b)$ with $c>b\ge0$. Suppose the three finite
residual partitions at $Y$ refine the corresponding ones
at $X$ in every required rank. If
\[
        |c_Y|>|b_Y|+2(n-1)|a_Y|,
\]
then the left, right and two-sided partitions at $Y$ refine
those at $X$.
\end{corollary}
\begin{proof}
Replace the three weights of $Y$ by their absolute values.
Sign transport preserves the partitions of the full group
and of every residual parabolic. Apply Theorem~\ref{th:end}
to the resulting nonnegative triple. The conclusion concerns
partitions. The chain specialization in Theorem~\ref{th:end}
retains its stated hypotheses.
\end{proof}

\begin{example}[Changing an end sign]\label{ex:change}
Let $n=2$ and $X=(1,0,0)$. The residual cells at $X$ are
indiscrete. For $Y=(4,1,-1)$ the strict bound is $4>1+2$,
so every right cell is contained in a signed support class.
At $Y=(3,1,-1)$ sign transport carries the right-cell equality
in Theorem~\ref{th:shell} for $(3,1,1)$ to the same equality
of sets of indices. In the notation of that theorem, $x_1=h_1$
has support zero and $w_1s_1=h_1s_0s_1s_2$ has support one.
Thus the strict absolute-value bound is attained at a change
of the right partition.
\end{example}
\roomfor{7}
\subsection{Integral comparison without an infinitesimal parameter}

The comparison also has an augmented module version. In the
following statement the smaller weights of $Y$ need not be
infinitesimal relative to the larger one. We use the finite
number of cells at $Y$ as specified in Section~\ref{sub:alc}.

\begin{theorem}\label{th:relativeB}
Let $X=(c_X,0,b_X)$ with $c_X>b_X\ge0$. Fix $0\le r\le n$
and take positive integer weights $Y$ with
\begin{equation}\label{eq:relativeB}
 c_Y>M_r(Y),\qquad
 b_Y>(n-r-1)a_Y\quad\text{if } b_X>0 .
\end{equation}
For any left, right or two-sided cell at $X$ of support size $r$,
its augmented integral module admits a filtration by the
augmented integral modules of all the corresponding $Y$-cells
contained in it, once each. The order respects the $Y$-preorder.

In particular the filtration assertion of Conjecture~B holds
for all the cells of these two weights if
$c_Y>b_Y+2(n-1)a_Y$ and, when $b_X>0$, also $b_Y>(n-1)a_Y$.
\end{theorem}
\begin{proof}
In the finite group $\mathfrak B_{n-r}$ the $Y$-cells refine the
$X$-cells by Section~\ref{sub:finiteinput}. If $b_X>0$ this uses the
asymptotic chamber in rank $n-r$, with ranks zero and one
immediate. If $b_X=0$ there is just one residual cell of each
kind. By Corollary~\ref{cor:resKL} at $Y$ and
Theorem~\ref{th:end} at $X$, every $Y$-cell meeting one of the
indicated $X$-cells is contained in it. We compare the modules in the dagger
convention. At augmentation all the lists in
Lemma~\ref{lem:res} are defined by the same elements of the
group algebra at $X$ and $Y$. Use the universal list with
arbitrary finite entries, and put $G^1=\Z[\mathfrak B_{n-r}]$ and
$L^1=\Z\otimes_{\mathcal A} L$, using augmentation.

Fix an inverse signed support $e\chi_r$. At either weight
the augmented left section obtained by fixing $e$ and a
residual left cell $D$ is
\begin{equation}\label{eq:resfun}
                        L^1\otimes_{G^1} V_D^1 ,
\end{equation}
where $V_D^1$ denotes the augmented finite left cell module.
Indeed take consecutive residual lower sets differing by $D$
in Lemma~\ref{lem:resKL}(2). The outside finite factor changes
under $\dagger$ by a diagonal sign and terms in earlier $e$,
as in its proof. The section is therefore the indicated tensor
product. At $X$ this is exactly one left cell module. At $Y$
it has a filtration by the individual left cell modules with
these data, by taking a linear extension within the section.
Apply the finite filtration to $V_D^1$ at $X$, using
\cite[Corollary~4.4]{ZFinite} for $b_X>0$ and the regular
module filtration for $b_X=0$. Tensoring is exact because
$L^1$ is free over $G^1$. This gives the desired filtration
after inserting the individual $Y$-cells in each section.

For two-sided cells the same argument uses a direct sum of
copies of the residual bimodule, one for every outside index
$(d,s;e,t)$, partition and monomial of Lemma~\ref{lem:res}.
We detail why isomorphisms of finite bimodules suffice here.
On these copies the left action is by matrices of left
multiplications in $G^1$, by~\eqref{eq:Lcol} and freeness.
For the right action the entries are sums of maps
$g\mapsto h g h'$ with $h,h'\in G^1$.
Indeed taking the adjoint of a list element gives
$T_e M^* g^* T_{d^{-1}}$, where $M$ is its middle expression
without the residual entry $g$. As in Lemma~\ref{lem:res},
$M^*$ is a left multiple of $p_r$. Expanding $T_e M^*$
in the basis of $L^1$ gives entries of the form $h g^*$.
Conjugating a left action by this involution gives sums of maps
of the asserted form. Thus the two actions pass to each
subquotient of the regular residual bimodule, and every
bimodule isomorphism on such subquotients acts entrywise.
Submodules and quotients here are taken by direct sums, so
this operation is exact and respects direct sums. Apply the
finite two-sided filtration and then use
Lemma~\ref{lem:resKL}(1) to insert the $Y$-cells with the
given residual two-sided cell.

In both arguments one can order the summands of a direct
sum at a finite step by a linear extension of their preorder.
For comparisons at fixed support size, and also fixed $e$
in the left case, the residual lower sets of
Lemma~\ref{lem:resKL} show that comparability implies
the corresponding residual comparison. Thus the concatenated
filtrations respect the order required in Conjecture~B.
Inversion gives the right assertion.
\end{proof}

\begin{example}
Take $X=(1,0,0)$ in rank three. There are four two-sided cells.
At support size $r=2$ there are $2^2\binom32=12$ inverse signed
supports. For $Y=(8,1,2)$ the inequality $8>2+4$ holds although
the residual weights are not in the open asymptotic chamber in
rank three. Theorem~\ref{th:relativeB} applies to every one of
the twelve left cells and to the full two-sided section. At
$X=(2,0,1)$, the same conclusion holds, for instance, for
$Y=(9,1,3)$, with the residual sign data retained.

Keep $X=(2,0,1)$ and now take $Y=(5,1,1)$. At support
sizes two and three, both inequalities in~\eqref{eq:relativeB}
hold. Thus the comparison applies there. At support sizes zero
and one the crossing of Theorem~\ref{th:shell} prevents even
refinement of the two-sided partitions.
\end{example}

\section{An obstruction from the translation lattice}\label{sec:obstruction}

There is a restriction on the first affine cell ideal which is
independent of the choice of a Kazhdan--Lusztig basis or of an order
on its cells. We work first with the notation of
Section~\ref{sub:bern}. The following argument is related to the
endomorphism-ring embeddings of \cite[\S\S3--4]{CKLS}.
We use the simple generic fibre to determine the entire coefficient
ring of a first ideal.

\begin{lemma}\label{lem:first}
Let $H$ contain $T=\C[X_0]$ and be finite and torsion-free over
its centre $Z=T^{W_0}$, with generic fibre as in~\eqref{eq:bern}.
Suppose a nonzero ideal of $H$ has a bimodule presentation
\eqref{eq:affdef} with $\dim_{\C} V=m$. Then $B=Z$ via the
central action, $m=N$, and $\Delta$ is free of rank one as a
$T$-module. In particular $T$ is free over $Z$.
\end{lemma}

\begin{proof}
Denote the ideal by $I$. In matrix coordinates over $B$ every
$z\in Z$ acts on the left and right by matrices $P_z,Q_z$ with
$P_z X=X Q_z$ for all $X\in\Mat_m(B)$. Taking $X=1$ and then the
matrix units shows that both matrices are a common scalar. This
embeds $Z$ into $B$, since $I$ is nonzero and torsion-free. As
$I=B^{m^2}$ over $Z$, $B$ is finite and torsion-free over $Z$.

Over $K$, the ideal is the whole simple algebra $\Mat_N(K)$.
Scalar multiplication by $K\otimes_Z B$ acts faithfully by
bimodule endomorphisms of that algebra. This endomorphism ring is
$K$, so $K\otimes_Z B=K$. Now $T$ is integrally closed and
$T\cap K=Z$, so $Z$ is normal. Finiteness gives $B=Z$.
Comparing dimensions gives $m=N$. This also excludes a nonreduced
coefficient algebra in the first step.

The module $\Delta$ is free of rank $N$ over $Z$. Since
$K\otimes_Z T=L$ and $[L:K]=N$, its generic fibre is one-dimensional
over $L$. The $Z$-torsion-free module $\Delta$ therefore identifies
with a fractional ideal of $T$. Clearing denominators and dividing
its finite set of generators by their greatest common divisor in
the Laurent polynomial ring, we may suppose $\Delta=I_0\subset T$
with no common irreducible divisor.

Choose $0\ne f\in I_0$. Write $N(f)=\prod_{w\in W_0}w(f)$.
Choose $g\in I_0$ divisible by none of the irreducible factors of
$N(f)$. Such $g$ exists by avoidance of a finite union of proper
complex vector subspaces. Since the set of prime factors is
$W_0$-stable, $N(f)$ and $N(g)$ are coprime in $T$. Both lie in
$I_0\cap Z$. Write any $h\in T$ in the $K$-basis of $L$ given
by a $Z$-basis of $I_0$. Multiplying its coordinates by either
norm puts them in $Z$, because $N(f)h,N(g)h\in I_0$.
Unique factorization puts the coordinates in $T$, hence in
$T\cap K=Z$. Thus $I_0=T$. This proves both freeness assertions.
\end{proof}

\roomfor{10}
\begin{theorem}[The first affine cell ideal]\label{th:first}
For a complex affine Hecke algebra with semisimple root datum,
the existence of a nonzero affine cell ideal implies
$\prod_i d_i=[P:X_0]$. In particular, for an irreducible
\emph{nonextended} affine Weyl group and any nonzero parameters,
a nonzero affine cell ideal for $*$ exists exactly in the following
types listed in~\eqref{eq:survivors}.
\begin{equation}\label{eq:survivors}
       \widetilde A_1,\qquad \widetilde C_n\ (n\ge2),\qquad
       \widetilde G_2,\qquad \widetilde F_4,\qquad \widetilde E_8 .
\end{equation}
Here $\widetilde B_2$ is counted as $\widetilde C_2$.
Consequently in all other irreducible nonextended types there is
no affine cellular filtration, even without compatibility with
Kazhdan--Lusztig cells.
\end{theorem}

\begin{proof}
Finiteness of $T$ over $Z$ follows by taking orbit polynomials
of a finite set of generators. The Bernstein presentation gives
finiteness and torsion-freeness of $H$. Apply Lemma~\ref{lem:first}
and~\eqref{eq:pittie}. For $X_0=Q$ this gives precisely
\eqref{eq:survivors}, with the duality of the two classical
diagrams as in Section~\ref{sub:bern}.

For sufficiency in this list, $w_0=-1$ and the involution fixes
$Z$ pointwise. Indeed~\eqref{eq:thetaadj} acts on $T$ by conjugation
by $T_{w_0}$ in this case, so its restriction to $Z$ is
the identity.

Use unnormalized generators $\widehat T_s$ of the finite subalgebra
with $(\widehat T_s-q_s)(\widehat T_s+1)=0$. Set
\[
                 E=\sum_{w\in W_0}\widehat T_w .
\]
Pairing $w$ and $sw$ gives $\widehat T_s E=q_s E$.
Thus $HE=TE\simeq T$ by the Bernstein basis, and $E^*=E$.
The $Z$-module $HE$ is free of rank $N$ by~\eqref{eq:pittie}.
There is a surjection of bimodules
\begin{equation}\label{eq:oneE}
 HE\otimes_Z EH\longrightarrow HEH,\qquad
               hE\otimes Eh'\longmapsto hEh'.
\end{equation}
It is well defined since $hE=0$ or $Eh'=0$ implies $hEh'=0$,
and central scalars can be moved across $E$. The formula uses a
single copy of $E$, even if $E^2=0$.
The source is free of rank $N^2$ over $Z$. The target becomes
the full matrix algebra over $K$, since $E\ne0$. Hence the map
is an isomorphism. Using a $Z$-basis on the left and its adjoint
on the right gives exactly~\eqref{eq:affdef} with $\nu=1$.
No division by the finite Poincar\'e polynomial was made.
\end{proof}

\begin{theorem}[Three first-ideal criteria]\label{th:firstforms}
For $Q\subseteq X_0\subseteq P$ as in Section~\ref{sub:bern},
let $H$ have nonzero complex parameters and the standard
linear anti-involution fixing $E$. Write $\mathrm F$ for
freeness of $T=\C[X_0]$ over $Z=T^{W_0}$ and $\mathrm C$
for pointwise invariance of $Z$ under $*$. The following
conditions are necessary and sufficient for the existence
of a nonzero two-sided ideal with the respective presentation.
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{requirement}&\text{formula}&\text{condition}\\
 \midrule
 \text{ordinary flip}& Xh=X\rho(h^*)^{\rm tr}
                                      &\mathrm F\text{ and }\mathrm C\\
 \text{coefficient involution on the right}
       &Xh=X\nu(\rho(h^*))^{\rm tr}&\mathrm F\\
 \text{multiplication alone}&X\circ Y=X\Psi Y&\mathrm F\\
 \bottomrule
\end{array}
\]
The first two rows require a bimodule presentation with
left action $\rho(h)X$ and involution $\nu(X)^{\rm tr}$.
The last row asks only for an algebra isomorphism with
$\Mat_m(B)$ carrying the displayed product for some affine
commutative complex algebra $B$ and some $\Psi\in\Mat_m(B)$.
When $\mathrm F$ holds, the last row can also be realized
with involution $\nu(X)^{\rm tr}$. No claim about the remaining
sections of a chain is implicit in these criteria.
\end{theorem}
\begin{proof}
For the first two rows, the proof of Lemma~\ref{lem:first}
uses only that the ambient left and right actions are
ordinary matrix multiplications over $B$. It gives $\mathrm F$
and identifies $Z$ with $B$ by the scalar embedding $j$.
In the first row, comparison of the two actions of a central
element gives
\[
       j(z)I_m=\rho(z^*)^{\rm tr}=j(z^*)I_m.
\]
This proves $\mathrm C$.

Suppose only the last row holds for an ideal $I$. Its generic
fibre is the whole of $\Mat_N(K)$. Clear a common central
denominator in an expression for $1_H$ in this fibre.
Then $I$ contains $z1_H$ for some $0\ne z\in Z$. This
element is central and regular in $I$, by torsion-freeness
of $H$ over $Z$. Left multiplication by any $h\in H$ is an
endomorphism of the right regular $I$-module, and similarly
on the other side. By \cite[Proposition~2.2]{CKLS} and its
opposite-ring version these actions are ordinary matrix
multiplications over $B$. The proof of Lemma~\ref{lem:first}
again gives $\mathrm F$.

Conversely, assume $\mathrm F$. The argument for
\eqref{eq:oneE} works for this lattice as well. The module
$EH$ is free, since $*$ carries a $Z$-basis of $HE$ to a
basis of $EH$ semilinearly for $\nu=*|_Z$. Write $h_iE$
for a basis of $HE$, and let $\rho$ be its representation.
The matrix unit $E_{ij}$ corresponds to $h_iEh_j^*$.
Taking adjoints in
$h^*h_j E=\sum_i \rho(h^*)_{ij} h_iE$ gives exactly the
second row and the stated involution. Under $\mathrm C$
the formula also gives the first row.

Finally $E$ has rank one in $\Mat_N(K)$ because $HE$ has
generic dimension $N$. Thus $E(K\otimes_Z H)E=KE$ and
$H\cap KE=ZE$. Indeed the coefficient of the finite identity
in the Bernstein expansion of $dE$, $d\in K$, is $d$,
which must lie in $T\cap K=Z$ if $dE\in H$.
Consequently $Eh_j^*h_kE=\Psi_{jk}E$ for some
$\Psi_{jk}\in Z$. Multiplication in the indicated coordinates
is $X\Psi Y$, as required.
\end{proof}

There is a useful necessary condition for the first row
even when the lattice is enlarged. For $\lambda\in Q$ the
orbit sum $\sum_{x\in W_0\lambda}\theta_x$ belongs to the
centre for every $X_0$ under consideration. By~\eqref{eq:thetaadj}
its adjoint is the orbit sum for $-\lambda$, since conjugation
fixes a central element. If $\mathrm C$ holds then each
$\lambda\in Q$ is negated by some $w\in W_0$. Thus the finitely
many spaces $\ker(w+1)$ cover $\Q\otimes Q$, by clearing
denominators. A finite union of proper linear subspaces
cannot cover this rational space. Consequently $-1\in W_0$.

\begin{corollary}\label{cor:neg}
For $\widetilde A_n$ with $n\ge2$, $\widetilde B_n$ with $n\ge3$,
$\widetilde D_n$ with $n\ge4$, $\widetilde E_6$ and
$\widetilde E_7$, the Hecke algebra over $\Z[\Gamma]$ admits no
affine cellular filtration at any weight. The same holds over
$\C[\Gamma]$.
\end{corollary}
\begin{proof}
Specialize the monomials to $1$ over $\C$. The splittings in the
definition preserve the filtration as a filtration by submodules.
The bimodule formulas and free columns specialize, with coefficient
algebra $\C\otimes_k B$ in each step. Discard zero sections. The
first nonzero ideal would contradict Theorem~\ref{th:first} at
the group algebra.
\end{proof}

\begin{example}[A genuine parameter wall]\label{ex:B3}
In $\widetilde B_3$ take the weight $a$ on the three conjugate
nodes and $b$ on the short end. The finite $B_2$ parabolic
already changes its cells at $a=b>0$. The translation root system
is $C_3$, and
\[
 P=\Z^3,\qquad Q=\{x\in\Z^3:x_1+x_2+x_3\text{ is even}\}.
\]
The fundamental weights have coordinate sums $1,2,3$. Hence
$(d_1,d_2,d_3)=(2,1,2)$ and $4>2=[P:Q]$. In fundamental
character coordinates the centre is
\[
 \C[x_2,x_1^2,x_1x_3,x_3^2]
    \simeq\C[x_2,U,V,W]/(UW-V^2)
\]
by \cite[Theorem~5.1]{Hamm}. Both open sides and the wall
have the same obstruction. The Kazhdan--Lusztig lower ideals
still exist. Their ability to furnish standard affine cell sections
is what fails.
\end{example}

\begin{example}[The role of the lattice]\label{ex:A2}
For $\widetilde A_2$ the two fundamental weights have degrees
$1,2$ in $P/Q=\Z/3$. Thus $\prod_i d_i=9$ and $[P:Q]=3$.
For a direct test put
\[
 S=\C[P]=\C[x,y,z]/(xyz-1),\qquad
 U=S^{S_3}=\C[s,t],\quad s=x+y+z,\quad t=xy+yz+zx.
\]
Give each of $x,y,z$ degree one modulo three. Then $T=S_0$
and $Z=U_0=\C[s^3,st,t^3]$. The equalities
\[
 z=s-x-y,\qquad x^3=sx^2-tx+1,\qquad
 y^2=(s-x)y-(x^2-sx+t)
\]
show that the six elements $x^iy^j$, $0\le i<3$, $0\le j<2$,
span $S$ over $U$. The field degree is six, so they form a
basis, with two elements in each degree.
For $\mathfrak m=(s^3,st,t^3)$ in $Z$ the quotient
$U/\mathfrak mU$ has basis $1,s,t,s^2,t^2$. Since
$\mathfrak m$ has degree zero,
\[
 \dim_\C T/\mathfrak mT
   =\dim_\C(S/\mathfrak m S)_0=2(1+2+2)=10,
 \qquad \rank_Z T=6 .
\]
Thus Lemma~\ref{lem:first} alone rules out a first affine
cell ideal for this lattice.

Our reference to \cite[Theorem~1.1]{GM} concerns the two families of
\cite[Examples~3.6--3.7 and \S4.1]{GM}. The conclusion cannot
extend to this nonextended $A_2$ lattice, since a split chain
over $\C[v^{\pm1}]$ would specialize at $v=1$ as in
Corollary~\ref{cor:neg}.
Passing to $P$ removes the freeness obstruction. At parameters
one, inversion on that lattice exchanges $s$ and $t$. More
generally, for every nonzero parameter the orbit of three
times the first fundamental weight in $Q$ is distinct from
its negative. In the above coordinates the two orbit sums
at parameter one are $x^3+y^3+z^3$ and
$x^{-3}+y^{-3}+z^{-3}$. Thus for $X_0=P$ the last two rows of
Theorem~\ref{th:firstforms} hold and the first fails. For $X_0=Q$ all three fail. The type $A$
examples in \cite[\S5]{KX} and \cite{Berry} use the extended
general linear group lattice. The lowest-ideal theorem of
\cite{GuilhotLow} also uses an extended affine group.
\end{example}

\begin{proposition}[The surviving tensor map]\label{prop:torsion}
In every nonextended type and at all nonzero complex parameters,
the kernel of~\eqref{eq:oneE} is exactly the $Z$-torsion submodule.
On any localization of the centre on which $T$ is free and $*$
fixes the centre pointwise, the localized ideal $HEH$ has the
affine cell presentation with those coefficients, provided the
localized centre is affine over $\C$.
\end{proposition}
\begin{proof}
The ranks of $HE$ and $EH$ over the centre are $N$ even without
freeness. For the latter use $*$, which acts by an automorphism
on the centre. The target is torsion-free, and the contraction
is a surjection which becomes an isomorphism over $K$. This proves
the kernel assertion. Under the stated local hypotheses the source
is free and the last argument of Theorem~\ref{th:first} applies.
\end{proof}

For instance, in Example~\ref{ex:B3} one can invert $U=x_1^2$.
Indeed $\C[P]$ is free over $\C[P]^{W_0}$ with a homogeneous
basis for the $P/Q$-grading by Steinberg's orbit construction
\cite[Theorem~2.2]{Steinberg}. Multiplying each odd basis element
by the homogeneous unit $x_1$ over this localization gives a
degree-zero basis after taking the degree-zero part.
The central involution is trivial since $w_0=-1$. Thus the
contraction yields an actual affine cell ideal on this principal
open set.

Among the types of~\eqref{eq:survivors}, the constructions of
Sections~\ref{sec:aff} and~\ref{sec:allC} give full chains in
$\widetilde A_1,\widetilde C_n,\widetilde G_2$. The first-ideal
test leaves open the question of complete chains for
$\widetilde F_4$ and $\widetilde E_8$. The obstruction in the
excluded types requires no assumption on P1--P15.

\subsection{Outside finite and affine type}

\begin{proposition}\label{prop:nonaff}
Let $S$ be finite. If any irreducible factor of $W$ is infinite
and nonaffine, the Hecke algebra over any field contains a free
associative algebra on two generators, at every choice of nonzero
parameters. Consequently it admits no affine cellular chain.
\end{proposition}
\begin{proof}
Work in that factor and totally order the generators. The language
of lexicographically first reduced words is regular. Indeed a
reduced word fails the test precisely when some suffix starting
with $s$ can begin instead with a smaller $t$. This holds precisely
when prefixing that suffix by $t$ gives a nonreduced word.
These are finite automaton tests by Section~\ref{sub:PI}: for a
given $t$ start the reduced-word automaton after reading $t$,
test a suffix starting with $s$ for rejection, and allow any
prefix before the test. A finite union over $t<s$, followed by
complementation within the reduced words, gives the assertion.

Take a deterministic automaton for these representatives and
discard states on no accepting path. It has exponentially many
accepted words. Some strongly connected component must contain
a state with two outgoing edges remaining in that component.
Otherwise each component is a single vertex or a directed cycle,
and a path is specified by finitely many choices of components,
entry and exit edges, and a bounded number of repetition counts,
each at most the path length. This gives a polynomial bound.

We use the two-cycle argument for regular languages, as in
\cite[pp.~6--7 of the preprint]{BelovM}. Return from the two
edges to that state, obtaining two loop words $u,v$ starting
with distinct letters. Any concatenation of the loops occurs
with the same fixed prefix and suffix in an accepted
word. These concatenations are reduced and represent distinct
group elements, since the words can be read uniquely and two
accepted words cannot represent the same element. Hence the
corresponding products of $T_u,T_v$ are distinct standard basis
vectors. This proves freeness. A free algebra on two letters has
no polynomial identity, as one can encode arbitrarily many
variables by distinct words of the same length. Now apply
\cite[Theorem~4.3(1)]{CKLS}.
\end{proof}

\begin{example}
In the free product of three groups of order two with generators
$s,t,u$, the two words $st,su$ already work. Their concatenations
are pairwise distinct reduced normal forms. The obstruction
persists at equal weights and at zero.
\end{example}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For (1) use the polynomial basis of Theorem~\ref{th:pol}
in Theorem~\ref{th:allC}. Lemma~\ref{lem:res} identifies the
grouped ideals over the three-parameter ring.
For (2) use Theorems~\ref{th:sharp} and~\ref{th:shell},
Corollary~\ref{cor:forces} and Theorem~\ref{th:morewalls}.
The chamber assertions in (3) are Theorem~\ref{th:aff},
Proposition~\ref{prop:infdi} and Theorem~\ref{th:mid}.
For the assertion on the ray put $b_X=0$ in
Theorem~\ref{th:relativeB}, using the description of the wall
cells in Theorem~\ref{th:end}. Finally, (4) follows from
Theorems~\ref{th:first} and~\ref{th:firstforms}.
\end{proof}

\end{document}